\documentclass[11pt,a4paper,headings=normal,numbers=noenddot,
               abstract=true,bibliography=totoc]{scrartcl}
\areaset{156mm}{236mm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{thm-restate}
\usepackage{microtype,booktabs,enumitem}
\usepackage[automark,headsepline=.3pt]{scrlayer-scrpage}
\usepackage{xcolor,xurl}
\definecolor{linkink}{HTML}{174965}
\usepackage[colorlinks=true,allcolors=linkink,
  pdftitle={Bounded Integer Optimization with Few Rows},
  pdfauthor={Klaus Jansen and Björn Schumacher},
  pdfsubject={The ILP Hypothesis and the complexity of bounded integer optimization},
  pdfkeywords={integer programming, bounded variables, fine-grained complexity,
               separable convex optimization}]{hyperref}
\usepackage{cleveref}
\usepackage{bookmark}
\clearpairofpagestyles
\automark{section}
\ihead{\headmark}
\ohead{\pagemark}
\setkomafont{pageheadfoot}{\normalfont\small}
\setkomafont{pagenumber}{\normalfont\small}
\setkomafont{title}{\normalfont\sffamily\bfseries\fontsize{19}{23}\selectfont}
\setkomafont{caption}{\small}
\setkomafont{captionlabel}{\small\bfseries}
\setcapindent{0pt}
\setlist{leftmargin=*,itemsep=3pt,topsep=4pt}
\allowdisplaybreaks[2]
\let\epsilon\varepsilon

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\pool}{\mathcal{I}}

\title{Bounded Integer Optimization with Few Rows}
\author{%
  \begin{tabular}{@{}c@{\qquad}c@{}}
    \href{https://orcid.org/0000-0001-8358-6796}{Klaus Jansen} &
    \href{https://orcid.org/0009-0002-2448-4794}{Björn Schumacher}\\
    \small\ttfamily\href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de} &
    \small\ttfamily\href{mailto:bsch@informatik.uni-kiel.de}{bsch@informatik.uni-kiel.de}\\[.25em]
    \multicolumn{2}{c}{\normalsize Kiel University}
  \end{tabular}}
\date{}

\begin{document}
\maketitle
\vspace{-2.5em}

\begin{abstract}
We present an algorithm for bounded integer programs with $m$ equations and constraint matrix $A$ where $\Delta$ is the largest absolute matrix entry.
Our algorithm minimizes linear and separable discrete convex objectives in $2^{O_\eta(m\log^2 m)}\Delta^{(1+\eta)m}\poly(I)$ time for every fixed $0<\eta\le1$.
This refutes the (Strong) ILP Hypothesis of Rohwedder and W\k{e}grzycki~[ITCS~2025].
We also prove conditional running-time lower bounds for binary integer programs and apply the algorithm to generalized $n$-fold integer programs.
\end{abstract}

\section{Introduction}\label{sec:intro}
We consider bounded integer programs with \(n\) variables and \(m\) equations with constraint matrix $A\in\Z^{m\times n}$, right-hand side \(b\in\Z^m\), and variable bounds \(\ell,u\in\Z^n\).
Given an objective function \(F\), the problem is
\begin{equation}\label{eq:box}
  \min\left\{ F(x) : Ax=b,\ \ell\le x\le u,\ x\in\Z^n\right\}.
\end{equation}
We write $\Delta=\max_{i,j}|A_{ij}|$ and assume \(\Delta\geq 1\).
Let $I$ denote the encoding length of the input.
We write $[n]=\{1,\ldots,n\}$.

Papadimitriou~\cite{pap81} gave pseudopolynomial algorithms for feasibility and linear optimization over nonnegative integer variables without upper bounds when the number $m$ of equations is fixed.
Later algorithms achieve $(\Delta\sqrt{m})^{O(m)}$ time up to polynomial input factors~\cite{c:ew,jrconv}.
For variables with upper and lower bounds, the algorithm of Eisenbrand and Weismantel~\cite{c:ew} gives $(m\Delta)^{O(m^2)}$ times a polynomial in the input length.
Rohwedder and W\k{e}grzycki~\cite{rwig} asked whether one could save a fixed power in the quadratic exponent, even for binary matrices and variables.
We show that it is possible to reduce the quadratic exponent by a nearly linear factor in \(m\) even for optimization and arbitrary \(\Delta\).

The objective is either an explicit integral linear function or a separable discrete convex function $F(x)=\sum_i f_i(x_i)$, i.e., a sum of integer-valued functions with nondecreasing forward differences, each given by an exact value oracle on its interval.
For oracle objectives, we assume that \(I\) also bounds query time and output length.
% Assign numbers in the introduction and reuse them at the proofs.
\begin{restatable}{theorem}{BoundedOptimization}\label{th:main}
For every fixed $0<\eta\le1$, a deterministic algorithm returns an optimal
solution of~\eqref{eq:box} or reports infeasibility in time
\[
  2^{O_\eta(m\log^2 m)}\,\Delta^{(1+\eta)m}\,\poly(I).
\]
\end{restatable}

For every fixed $m$ and $\epsilon>0$, Chen, Mao and Zhang \cite[Corollary~1.3]{cmzf} give a deterministic feasibility algorithm with running time $O_{m,\epsilon}(\Delta^{m+\epsilon}\poly(I))$.
Their first optimization algorithm~\cite[Theorem~1.1]{cmzo} has running time \(O_{m,\epsilon}(\Delta^{2m+\epsilon}\poly(I))\) for linear costs.
Subsequently, Chen, Mao and Zhang~\cite[Theorem~1.1 and Corollary~1.2]{cmzfast} decreased the exponent to achieve a running time of \(O_{m,\epsilon}(\Delta^{(\max\{\rho,3/2\}+\epsilon)m}\poly(I))\) where \(\rho\) is an achievable exponent for witnessed \((\min, +)\)-convolution.
Using known convolution algorithms, they obtain explicit exponents of $1.99986m$ deterministically and $1.9602m$ with randomization.
Our algorithm builds on the work of Chen, Mao and Zhang. We extend their approach to separable discrete convex objectives, reduce the exponent of \(\Delta\) for optimization to arbitrarily close to \(m\), and obtain an explicit small dependence on the number of constraints.

The ILP Hypothesis~\cite[Hypothesis~1]{rwig} rules out a $2^{O(m^{2-\epsilon})}\poly(n)$ algorithm for bounded integer feasibility with $\Delta=O(1)$ for every fixed $\epsilon>0$.
Rohwedder and W\k{e}grzycki~\cite[Theorem~2]{rwig} showed that a power saving for bounded integer feasibility is equivalent to one for each of Binary Closest String, Discrepancy Minimization, Set Multi-Cover, and Set Multi-Packing for specific parameterizations.
By item (2) of their theorem, it suffices to establish such a running time for binary matrices and binary variables with \(n\le m^{O(m)}\). We may assume that \(0\le b_i\le n\) for every \(i\), since otherwise the instance is infeasible. Consequently, \(I=\operatorname{poly}(m,n)\). Applying Theorem 1 with the zero objective and \(\eta=1\) gives a running time of \(2^{O(m\log^2m)}\operatorname{poly}(n)\). This refutes the ILP Hypothesis and implies faster algorithms for all four equivalent problems.

Rohwedder and W\k{e}grzycki also introduced the Strong ILP Hypothesis~\cite[Hypothesis~3]{rwig}.
For every fixed $\delta\ge0$ and $\epsilon>0$, the Strong ILP Hypothesis rules out a $2^{O(m^{\delta+2-\epsilon})}\poly(n)$ algorithm for bounded integer feasibility with $\Delta=2^{m^\delta}$.
To compare our running time with the formulation of the Strong ILP
Hypothesis, we assume that the right-hand side and the variable
bounds have binary encoding length polynomial in $m$ and $n$.
Since $\log\Delta=O(m^\delta)$ for fixed $\delta\ge0$, the total
input length satisfies $I=(m+n)^{O(1)}$. Consequently, any
polynomial dependence on $m$ can be absorbed into the exponential
factor, leaving only a polynomial dependence on $n$.
Taking the zero objective and
$\eta=1$ in Theorem~\ref{th:main} gives a deterministic algorithm with running time
\[
  2^{O(m\log^2 m+m^{1+\delta})}\poly(I) \leq 2^{O(m^{\delta + 2 - \epsilon})}\poly(n)
\]
whenever $\log_2\Delta=O(m^\delta)$ for every fixed \(0 < \epsilon < 1\), refuting the Strong ILP Hypothesis.

\subsection{Generalized \texorpdfstring{$n$}{n}-fold programs}

Here $n$ counts blocks of variables, called \emph{bricks}. Write
$x=(x_1,\ldots,x_n)$ with $x_i\in\Z^{t_i}$ and $\ell_i\le x_i\le u_i$.
A bounded integer program has \emph{generalized $n$-fold structure} if
its constraint matrix $M$ and equations have the form
\[
 M=\begin{pmatrix}
      A_1 & A_2 & \cdots & A_n \\
      B_1 &     &        &     \\
          & B_2 &        &     \\
          &     & \ddots &     \\
          &     &        & B_n
    \end{pmatrix},
 \qquad
 \begin{aligned}
   \sum_{i=1}^n A_i x_i &= b^0 &&\text{($r$ linking equations)},\\
                B_i x_i &= b^i &&\text{($s$ local equations per brick)}.
 \end{aligned}
\]
Blank blocks are zero. The right-hand sides are $b^0\in\Z^r$ and
$b^i\in\Z^s$ for $i\in[n]$. Each brick may have its own width $t_i$,
linking matrix $A_i\in\Z^{r\times t_i}$ and local matrix
$B_i\in\Z^{s\times t_i}$. Thus $M$ has $r+ns$ rows and
$N=\sum_i t_i$ columns, and $\Delta=|M|_\infty$.

We adapt the augmentation algorithm of
Jansen, Lassota and Rohwedder~\cite{jlr}. Their algorithm finds the
best change within a brick for each prescribed linking increment and
combines these changes using the layered dynamic programming framework
of Hemmecke, Onn and Romanchuk~\cite{nfhor}. We apply Theorem~\ref{th:main}
to the resulting $(r+s)$-row problems, improving the dependence on $s$
and allowing separable discrete convex costs.

\begin{restatable}[Generalized $n$-fold optimization]{theorem}{NfoldOptimization}
\label{th:nfold}
Let $r,s\ge1$ and $d=r+s$. For a generalized $n$-fold program with a
linear or separable discrete convex objective, a deterministic algorithm
returns an optimal solution or reports infeasibility in time
\[
  2^{O(d\log_2^2 d+r^2s\log(rs+2))}\,
  \Delta^{2r(r+1)(s+1)}\,\poly(I).
\]
\end{restatable}

\begin{samepage}
Table~\ref{tab:nfold} shows the gain when there are few linking equations.
For fixed $r$ and growing $s$, the earlier explicit bounds have a factor
$(s\Delta)^{O_r(s^2)}$. Theorem~\ref{th:nfold} reduces the exponent of
$\Delta$ to $2r(r+1)(s+1)$ and the exponent of $2$ in the remaining
row factor to $O_r(s\log^2 s)$. With a single linking equation, the
running time for both linear and separable convex objectives is
\[
  2^{O(s\log^2(s+1))}\,\Delta^{4(s+1)}\,\poly(I).
\]
When $r=s=k$, the explicit bounds all give $(k\Delta)^{O(k^3)}$.
Several earlier algorithms~\cite{cehrw,hk,jlr} achieve near-linear
dependence on the number of variables. Our algorithm has a $\poly(I)$ factor.
\end{samepage}

\begin{table}[htbp]
\centering
\caption{Parameter dependence for $n$-fold optimization, omitting polynomial
input factors. Write $d=r+s$ and $P=rs(\Delta+1)$. Cslovjecsek et al.\
count arithmetic operations. Hunkenschr\"oder et al.\ use a comparison
oracle and leave the computable function $g$ unspecified.}\label{tab:nfold}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Objective & Parameter factor \\
\midrule
Eisenbrand et al.~\cite[Cor.~97]{nfaugment}
  & Separable convex & $P^{O(r^2s+rs^2)}$ \\
Jansen, Lassota and Rohwedder~\cite{jlr}
  & Linear & $P^{O(r^2s+s^2)}$ \\
Cslovjecsek et al.~\cite[Cor.~6.2]{cehrw}
  & Linear & $2^{O(rs^2)}P^{O(r^2s+s^2)}$ \\
Hunkenschr\"oder et al.~\cite[Thm.~2]{hk}
  & Separable convex & $g(d,\Delta)$ \\
\midrule
Theorem~\ref{th:nfold}
  & Separable convex & $2^{O(d\log^2 d+r^2s\log(rs+2))}\Delta^{2r(r+1)(s+1)}$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Conditional lower bounds}

The classical lower bound for feasibility with explicit inputs rests on the Exponential Time Hypothesis (ETH).
Under ETH, Knop, Pilipczuk and Wrochna~\cite[Theorem~1]{kpw} ruled out running time $2^{o(m\log m)}\poly(I)$.
In light of recent reports of subexponential algorithms for $3$-SAT~\cite{mazorpass,aftereth}, we give two reductions independent of ETH.

The first reduction (Section~\ref{sec:clique-linear}) starts from parameterized Clique. Following
Molter~\cite{molter}, we write $h=o_{\mathrm{eff}}(g)$ for nonnegative
functions if there is a computable cutoff $T$ such that
$h(m)\le g(m)/j$ for every integer $j\ge1$ and every $m\ge T(j)$.

\begin{restatable}[Explicit binary instances]{theorem}{BinaryLowerBounds}
\label{th:clique-linear}
Consider $Ax=b$ with $A\in\{0,1\}^{m\times p}$,
$x\in\{0,1\}^p$ and $b\in\Z_{\ge0}^m$. Either of the following
deterministic algorithms would imply $\mathrm{FPT}=\mathrm{W[1]}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An algorithm minimizing an explicit linear objective with
nonnegative integer coefficients in
$2^{o_{\mathrm{eff}}(m\log(m+2))}I^{O(1)}$ bit operations.
\item An algorithm deciding feasibility in $2^{O(m)}I^{O(1)}$
bit operations.
\end{enumerate}
\end{restatable}

The second reduction (Section~\ref{sec:grid-clique}) keeps the input length polynomial in $m$.
Szeider's $k\times k$ Clique Hypothesis~\cite{szeider} rules out a
deterministic $2^{o(k\log k)}$ algorithm for deciding whether a graph
with $k$ rows of $k$ vertices has a clique containing one vertex from each row.

\begin{restatable}[Feasibility with polynomial input length]{theorem}{GridCliqueLowerBound}
\label{th:grid-clique}
Under the $k\times k$ Clique Hypothesis, feasibility with a binary
matrix, binary variables and nonnegative integer right-hand sides
admits no deterministic $2^{o(m\log m)}I^{O(1)}$ algorithm,
even for $I=m^{O(1)}$.
\end{restatable}

\subsection{Algorithmic overview}\label{sec:overview}

Our algorithm is recursive. In addition to the current constraint
matrix, variable bounds and objective function, each recursive call
takes a \emph{list of right-hand sides and objective thresholds}
$(t_1,s_1),\ldots,(t_q,s_q)$ as a parameter. The call seeks an index $j\in[q]$ and an integer vector
$x$ within the current bounds such that
\[
                 Ax=t_j \qquad\text{and}\qquad F(x)<s_j .
\]
Thus $s_j$ is a strict upper bound on the cost, which we call the
\emph{allowance} for $t_j$. The call returns a solution for any one
pair or reports that no pair admits a solution. Since costs are
integral, the single pair $(b,v+1)$ tests whether the original problem
has a solution of cost at most $v$. Once we have established feasibility,
binary search finds the least such $v$.

To simplify the exposition, we view each unit increase of a variable above its lower bound as an item. Its weight is the corresponding column of \(A\), and its cost is the marginal increase in the objective. Convexity ensures that the marginal costs are nondecreasing. These items are represented implicitly.

Suppose we fix some variables. If they contribute $a$ to the equations
and $c$ to the cost, the pair $(t,s)$ becomes $(t-a,s-c)$ for the
remaining variables. By trying several assignments to the same set of
variables, we obtain a list of pairs that we can pass to a single
recursive call.

Trying every assignment to a large set of items would be too costly.
Instead, we first allow fractions of items. We discard a pair $(t,s)$
if even a fractional selection cannot reach $t$ at cost below $s$.
An empty list means failure. If no items remain, we succeed exactly
when the list contains a pair $(0,s)$ with $s>0$. Otherwise the
fractional problem guides the recursion.

\begin{description}[style=multiline,leftmargin=4.5em,font=\normalfont\bfseries]
\item[Face.] If $t$ lies on the boundary of the set of attainable
fractional right-hand sides, some choices are forced. Every selection
reaching $t$ must agree on which of these items to take. Fixing them
leaves fewer independent equations.
\item[Thin.] For an interior target, we try moving $t$ by a prescribed
multiple of each column, in both directions. We ask whether both
new targets are attainable at an average fractional cost of at most
$s$. If this test fails for some column, we round a cheapest fractional
solution at $t$. We can identify a set of items on which every
integral solution of cost below $s$ differs from this rounding in
only a bounded number of choices. A table collects the resulting
pairs for a recursive call on the remaining items.
\item[Deep.] If every column passes the test, we set aside items to
correct errors when rounding a fractional solution. A further test
may produce a solution or rule out a whole group of pairs. Otherwise
we recurse in one of two ways. We can restrict the remaining items
so that their columns generate a smaller set of integer combinations,
or we can add an equation with only a few possible right-hand sides
for each pair.
\end{description}
Nearby targets can share the same table in the thin case or the same
set of items for rounding in the deep case. This sharing limits the
total work across the recursive calls.

\paragraph{Organization.}
Section~\ref{sec:struct} establishes the reductions on a single target
and on a group of targets. Section~\ref{sec:params} combines them
into the algorithm and proves correctness.
Sections~\ref{sec:reserve-construction}--\ref{sec:thin-scale}
construct the reserve, the cover of the targets and the thin transfer.
Section~\ref{sec:time} completes the proof of Theorem~\ref{th:main}.
Section~\ref{sec:nfold} treats generalized $n$-fold programs, and
Section~\ref{sec:bounds} proves conditional lower bounds for binary
integer programs.

\section{Structural reductions for a target}\label{sec:struct}
\subsection{Fractional targets and their neighbourhoods}\label{sec:interfaces}

We reserve $I$ for the input measure and write $\pool$ for a pool
of items. A \emph{label} identifies one copy of an item, so two labels
may have the same weight and cost. Label $i$ has a column $a_i$ and an integer cost $c_i$.
A query $q=(t_q,s_q)$ consists of an integer target and an integer allowance. It is
\emph{attainable} on the label set $\pool$ if
there is an $x\in\{0,1\}^{\pool}$ with $A_{\pool}x=t_q$ and $c_{\pool}^{\mathsf T}x<s_q$.
We call such an $x$ a strict solution. For $E\subseteq \pool$, the
notation $A_Ex_E$ and $c_E^{\mathsf T}x_E$ refers only to the labels in $E$.
On a fixed pool we abbreviate $A_{\pool},c_{\pool}$ to $A,c$.
Section~\ref{sec:window} represents the original box by such labels.
Each call works in the span of its current columns. We use $r$ for
its rank, which can differ from the original number $m$ of rows.
We also use $q$ locally as an integer dimension parameter in the
reserve construction, where it is never a query.

For a finite labelled pool of columns \(a_i\) and costs \(c_i\), set
\[
 Z(\pool)=\left\{\sum_{i\in \pool}a_ix_i:0\le x_i\le1\right\},\qquad
 f_{\pool}(t)=\min\{c^{\mathsf T}x:Ax=t,\ 0\le x\le1\}.
\]
Take \(f_{\pool}=+\infty\) off \(Z(\pool)\). Its epigraph
\(\mathcal E_{\pool}=\{(t,s):s\ge f_{\pool}(t)\}\) is a closed convex
polyhedron. For \(q=(t,s)\) of positive gap
\(g_q=s-f_{\pool}(t)\), define the centred Macbeath body and its weight
projection by
\[
 M(q)=(\mathcal E_{\pool}-q)\cap(q-\mathcal E_{\pool}),\qquad
 Q_q=\operatorname{proj}_{t}M(q).
\]
Equivalently,
\begin{equation}
 Q_{(t,s)}=\{u:f_{\pool}(t+u)+f_{\pool}(t-u)\le2s\}.
 \label{eq:paired-cost}
\end{equation}
When \(t\in\operatorname{relint}Z(\pool)\), these are compact symmetric
convex bodies, full-dimensional in their respective affine spans.
Indeed the box image is bounded, the two height inequalities bound
the last coordinate, and the positive gap gives a relative interior
point of the epigraph. All statements below are in the current column
span, with its generated lattice $\Lambda_{\pool}=\sum_{i\in \pool}\mathbb Z a_i$ of full rank there.

Write $P_{\pool}=\conv\{\pm a_i:i\in \pool\}$ and $r=\rank \pool=\dim\Span\{a_i:i\in \pool\}$.
For $r>0$ the normalized column volume is
\[
  \Psi(\pool)=\frac{r!}{2^r}\frac{\vol_r(P_{\pool})}{\operatorname{covol}(\Lambda_{\pool})} .
\]
In rank zero set $P_{\pool}=\{0\}$ and $\Psi(\pool)=1$.
For a symmetric body $Q$ containing zero in its relative interior,
$\|a\|_Q=\inf\{d\ge0:a\in dQ\}$ denotes its gauge on its span, and
$h_Q(p)=\sup_{u\in Q}p^{\mathsf T}u$ its support function. A supporting price
at $t$ is a subgradient of $f_{\pool}$ in the column span.

The proofs use two neighbourhoods of a query. Its working window is
$S_q=Q_q\cap H_wP_{\pool}$ for a common radius $H_w$. Its smaller buffer at
recursion depth $i$ consists of the generated-lattice points in
$t_q+(\varepsilon_iQ_q\cap H_{b,i}P_{\pool})$. The radii decrease on each
edge and $0<\varepsilon_i<1$. The \emph{mass} of a batch counts the union
of its buffers,
\begin{equation}\label{eq:mass}
 w=\left|\bigcup_q\big(t_q+(\varepsilon_i Q_q\cap H_{b,i}P_{\pool})\big)\cap\Lambda_{\pool}\right| .
\end{equation}

For a displacement charged to a source we will need the margin
\begin{equation}\label{eq:margin}
   p-t_q\in(\varepsilon_i-\lambda)Q_q\cap(H_{b,i}-\lambda H_w)P_{\pool}.
\end{equation}
Section~\ref{sec:params} fixes these scales. The algorithm can construct
its groups without first enumerating the union in \eqref{eq:mass}.

If a transfer fixes the labels in $E$ to an assignment $Y$, it records
$(t_q-A_EY,s_q-c_E^{\mathsf T}Y)$ on $\pool\setminus E$. Appending $Y$ to fractional
witnesses at two opposite displacements embeds the child's displacement
body into $Q_q$. The same inclusion holds after projection onto the old
rows when a transfer also introduces a new row. If several transfers
reach the same target, the inclusion holds at the source attaining the
retained allowance \cite[equation~(6.3)]{cmzo}.

\subsection{Forced choices on a face}

\begin{lemma}[Forced coordinates on a face]\label{lem:faces}
Suppose $t$ belongs to the relative interior of a proper face $F$ of
$Z(\pool)$. Take a linear functional $p$ whose maximizers on $Z(\pool)$ are
exactly $F$. Put $R=\{i:p^{\mathsf T}a_i=0\}$ and $E=\pool\setminus R$.
Every fractional or integral representation of $t$ has
\[
       x_i=y_i:=\mathbf 1_{\{p^{\mathsf T}a_i>0\}}\qquad(i\in E).
\]
Writing $d_F=A_Ey$ and $c_F=c_E^{\mathsf T}y$, the original query $(t,s)$
is attainable exactly when $(t-d_F,s-c_F)$ is attainable on $R$.
Adjoining $y$ recovers a witness. The new rank is $\dim F<\rank \pool$.
For the nested radii of \eqref{eq:mass}, the sum of the masses of
the children, one per occupied proper face, is at most the parent mass.
\end{lemma}
\begin{proof}
Maximizing $p^{\mathsf T}Ax$ over the unit box gives
$\sum_i\max(0,p^{\mathsf T}a_i)$. A representation of a point in $F$
attains this sum, so each nonzero summand coefficient forces its
maximizing endpoint. The remaining coordinates may range over their
whole box when generating the face. Thus $F=d_F+Z(R)$, and for
every $u\in F$,
\[
                    f_{\pool}(u)=c_F+f_R(u-d_F).
\]
This proves the rank and witness claims. The forced coordinates can
also be found by minimizing and maximizing the count of each column
type subject to $Ax=t$ in the fractional box. Indeed $t-d_F$ is in
the relative interior of $Z(R)$ and has a representation with every
remaining bit strictly between zero and one. To obtain it, extend slightly the ray
from the image of the box centre through $t-d_F$ in $Z(R)$ and take
a convex combination with the box centre.

If $u\in Q_{(t,s)}$, both $t+u$ and $t-u$ are in $Z(\pool)$. Their
midpoint maximizes $p$, so both points are in $F$. The identity for
$f_{\pool}$ on $F$ now shows that the parent and residual displacement
bodies are equal. Translating every child buffer by the same $d_F$
therefore embeds it into the parent buffer union, since
$P_R\subseteq P_{\pool}$, $\Lambda_R\subseteq\Lambda_{\pool}$, and the radii
decrease. A translated point has the form $t+\varepsilon u$ with
$u\in Q_{(t,s)}$ and $0<\varepsilon<1$. It belongs to
$\operatorname{relint}F$, being an interior convex combination of
$t$ and $t+u\in F$. Distinct faces have disjoint relative interiors,
which proves the mass bound \cite[Lemma~7.1]{cmzo}.
\end{proof}

\subsection{A transfer for one thin target}

Consider a positive-gap query $v=(t_v,s_v)$ with
$t_v\in\operatorname{relint}Z(\pool)$ and $r=\rank \pool>0$. For a
threshold $K>0$, call $v$ \emph{deep} if $2KP_{\pool}\subseteq Q_v$
and \emph{thin} otherwise. The test needs only the columns, since
$P_{\pool}=\conv\{\pm a_i:i\in \pool\}$. Fix a working radius $H_w$
and write $S_v=Q_v\cap H_wP_{\pool}$.

\begin{lemma}[Residual targets for a thin query]\label{lem:single-thin}
Let $v$ be thin with $t_v\in\Lambda_{\pool}$, and take a scale $2K\le g\le H_w/r$.
Partition the labels into
\[
         R=\{i:g a_i\in Q_v\},\qquad E=\pool\setminus R .
\]
Then $E$ is nonempty. There is a table, indexed by lattice points
in $6S_v$, that produces a set of residual queries on $R$ with
the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every strict solution $x$ of $v$, some residual query
has target $A_Rx_R$ and allowance greater than $c_R^{\mathsf T}x_R$.
\item Each residual $(u,\sigma)$ has a recorded assignment
$Y\in\{0,1\}^E$ with
\[
         u=t_v-A_EY,\qquad \sigma=s_v-c_E^{\mathsf T}Y .
\]
Thus any strict solution at $(u,\sigma)$ extends to one at $v$
by adjoining its recorded $Y$.
\end{enumerate}
In particular $v$ is attainable if and only if at least one
residual query is attainable.
\end{lemma}
\begin{proof}
Thinness and symmetry give a column $a_i$ with $2Ka_i\notin Q_v$.
Convexity and $g\ge2K$ give $i\in E$. Take a fractional optimum
$x^0$ at $t_v$ and round each $x_i^0$ to its nearest endpoint
$e_i$, choosing zero at a tie. Initialize the table at displacement
zero with allowance $s_v-c_E^{\mathsf T}e_E$. Process each transferred label
$i\in E$ once. Keeping $e_i$ leaves the entry unchanged. Flipping
$e_i$ subtracts $(1-2e_i)a_i$ from its displacement and
$(1-2e_i)c_i$ from its allowance. After each update discard
displacements outside $6S_v$ and keep the largest allowance per
displacement with a predecessor attaining it.

To see why clipping is exact, take a strict integral solution $x$.
For any subset $J$ of its flipped labels in $E$,
$|x_i-e_i|\le2|x_i-x_i^0|$. Apply
Lemma~\ref{lem:deviations} with both queries equal to $v$.
Its zonotope and norm bounds give
\[
       \sum_{i\in J}(x_i-e_i)a_i\in6Q_v,\qquad
       \sum_{i\in J}\|a_i\|_{Q_v}\le6r .
\]
Each transferred column has gauge greater than $1/g$, so
$|J|\le6rg\le6H_w$. As each signed column belongs to $P_{\pool}$,
the sum also lies in $6H_wP_{\pool}$. By symmetry every prefix of the
path for $x_E$ stays in $6S_v$. At a common displacement a larger
allowance permits the same subsequent flips and remaining solution.
Hence the final displacement for $x_E$ survives with allowance at
least $s_v-c_E^{\mathsf T}x_E>c_R^{\mathsf T}x_R$.

At any final displacement $z$ output the target
$t_v-A_Ee_E+z$ and the stored allowance. Tracing the retained
predecessor gives the actual choices $Y$ with
$z=-A_E(Y-e_E)$ and the asserted cost. This proves both properties.
A subsequent lattice, zonotope or positive-gap test on $R$ can
discard only residuals with no strict integral solution.
\end{proof}

\paragraph{Deviations from a fractional optimum.}
The clipping argument uses both the size of each partial weight in $Q_v$
and the number of large columns it contains. The next two lemmas prove
these bounds for every source close enough to an anchor, allowing the
same proof to apply to a batch.

\begin{lemma}[Norm sum for a contained zonotope]
\label{lem:norm-sum}
Let \(Q\) be a full-dimensional origin-symmetric convex body in rank \(r\) and
suppose \(\sum_i b_i[-a_i,a_i]\subseteq cQ\), \(b_i\ge0\).
Then \(\sum_i b_i\|a_i\|_Q\le cr\).
\end{lemma}
\begin{proof}
Choose a determinant-maximizing basis \(v_1,\ldots,v_r\in Q\),
which exists by compactness. Its coordinate functionals \(\lambda_j\)
satisfy \(|\lambda_j(x)|\le1\) on \(Q\), by column replacement,
and their symmetric coordinate crosspolytope lies in \(Q\).
Thus \(\|x\|_Q\le\sum_j|\lambda_j(x)|\). Taking support functions
of the assumed containment in each \(\lambda_j\) gives
\(\sum_i b_i|\lambda_j(a_i)|\le c\). Summing proves the result.
The algorithm uses this estimate without computing the maximizing basis.
\end{proof}

The following form of \cite[Lemma~6.3]{cmzo} keeps the intermediate dilation
$2+\gamma$, which is visible in their construction of the two witnesses. We give the
argument for the precise capture condition used here.
\begin{lemma}[One-sided allowance and deviations]
\label{lem:deviations}
Let \(v=(t_v,s_v)\) have gap \(a>0\) and
\(t_v\in\operatorname{relint}Z(\pool)\). Let
\(\pi\in\partial f_{\pool}(t_v)\), and let \(x_0\) be an optimal
fractional assignment there. Suppose \(q=(t_q,s_q)\) has positive gap
\(g_q\le a\) and \(h=t_q-t_v\in\gamma Q_v\),
\(0<\gamma<1/3\). Set
\(a_q=s_q-f_{\pool}(t_v)-\pi(t_q-t_v)\). Then
\[
 0<g_q\le a_q\le(1+2\gamma)a.
\]
For every \(x\in[0,1]^{\pool}\) with \(Ax=t_q\) and
\(c^{\mathsf T}x<s_q\),
\[
 \sum_i|x_i-x_{0i}|[-a_i,a_i]\subseteq(2+\gamma)Q_v
 \subseteq3Q_v,\qquad
 \sum_i|x_i-x_{0i}|\|a_i\|_{Q_v}\le3r.
\]
\end{lemma}
\begin{proof}
The excess \(V(t)=f_{\pool}(t)-f_{\pool}(t_v)-\pi(t-t_v)\) is nonnegative.
For \(u\in Q_v\), \eqref{eq:paired-cost} yields
\(V(t_v+u)+V(t_v-u)\le2a\). Convexity therefore gives
\(V(t_q)\le2\gamma a\), and \(a_q=g_q+V(t_q)\) proves
the first assertion.

For a box assignment \(z\), write its excess cost as the affine
nonnegative function
\(\mathcal C(z)=c^{\mathsf T}z-f_{\pool}(t_v)-\pi(Az-t_v)\).
Nonnegativity follows from the supporting inequality for \(f_{\pool}\),
and \(\mathcal C(x_0)=0\). There is a box-feasible \(z^-\) of
target \(t_v-h/\gamma\) with \(\mathcal C(z^-)\le2a\), by the
paired witnesses in \(Q_v\). For any
\(|\delta_i|\le|x_i-x_{0i}|\), put
\[
 y^\pm=\frac{x+x_0\pm\delta+\gamma z^-}{2+\gamma}.
\]
Each \(x_i+x_{0i}\pm\delta_i\) lies between \(2\min(x_i,x_{0i})\) and \(2\max(x_i,x_{0i})\), so
both \(y^\pm\) are in the unit box. Their targets are
\(t_v\pm A\delta/(2+\gamma)\), and their mean excess cost is
less than
\[
 \frac{a_q+2\gamma a}{2+\gamma}
 \le\frac{1+4\gamma}{2+\gamma}a<a.
\]
The affine supporting parts cancel between opposite targets.
Consequently \(A\delta/(2+\gamma)\in Q_v\), proving the zonotope
containment. Lemma~\ref{lem:norm-sum} proves the norm sum.
\end{proof}

\subsection{A common transfer for several thin targets}

\begin{lemma}[A shared table for thin targets]\label{lem:shared-thin}
Let $\mathcal G$ be a set of thin queries on the same labelled pool $\pool$,
with targets in $\Lambda_{\pool}\cap\operatorname{relint}Z(\pool)$ and an anchor
$v\in\mathcal G$. Suppose that, for some
$0<\gamma<1/3$, every $q\in\mathcal G$ satisfies
\[
       0<g_q\le g_v,\qquad t_q-t_v\in\gamma S_v .
\]
Use the partition $E,R$, fractional optimum and reference endpoints
of Lemma~\ref{lem:single-thin} at $v$. A single table in $7S_v$
produces residual queries on $R$ such that some query in
$\mathcal G$ is attainable exactly when some residual is attainable.
For every strict solution of a source, its restriction to $R$
solves a retained residual. Every residual solution extends to a
strict solution of its recorded source.
\end{lemma}
\begin{proof}
Initialize one entry per source, at displacement $h_q=t_q-t_v$
with allowance $s_q-c_E^{\mathsf T}e_E$, and perform the same updates as in
Lemma~\ref{lem:single-thin}. For an affordable $x$ at $q$,
Lemma~\ref{lem:deviations} compares $x$ to the same $x^0$
at $v$. The prefix argument gives a displacement in $6S_v$ relative
to $h_q$, so the absolute displacement lies in
$(6+\gamma)S_v\subseteq7S_v$. If another source or another history
supplies a larger allowance at that index, all further updates act
on the same labels and on the same index. The final target is
$t_v-A_Ee_E+z$ regardless of source. For the source $q$ and
assignment $Y$ traced from its retained entry, this target is
$t_q-A_EY$ and the allowance is $s_q-c_E^{\mathsf T}Y$. Adjoining $Y$
therefore recovers a witness for that $q$.
\end{proof}

Lemma~\ref{lem:cover} constructs the groups and supplies
$\gamma=3\alpha$. It first groups comparable lattice sections in the
same affine plane and then covers nearby sources within each class.
Each selected group uses an actual eligible query of maximum gap as
its anchor. Processing the assigned sources together with that anchor
preserves the disjunction even if an anchor appears in several groups.
The cover bounds the total number of parent buffer points charged
across the groups. Lemma~\ref{lem:thin} then chooses one common scale
per anchor by comparing consecutive sections of $P_{\pool}$. These two
bounds account for the work of the shared tables.

\subsection{Four outcomes for a deep target}\label{sec:deep}
Let $b=(t_b,s_b)$ be a surviving query of positive rank and positive
gap. When $2KP_{\pool}\subseteq Q_b$, the fractional relaxation can move in
both directions along every column and still satisfy the paired cost
bound. This gives enough inexpensive labels to set some aside for
rounding. The first test transfers the labels outside the cheap pool kept for
rounding. The allowance left by this trial determines whether
to restrict the lattice or to examine a fibre over a residual target.
For a single query take $v=b$. The same reserve and fibre test serve
a group of nearby deep queries, as in the lattice restoration and
fibre construction of Chen, Mao and Zhang \cite[Sections~8--10]{cmzo}.

Two constructive results enter the test. The reserve theorem
(Theorem~\ref{th:reserve}) partitions cheap labels
and lifts their columns to a lattice in which every small rounding error
is corrected by a recorded subset of the reserve. On a given rational
fibre, Lemma~\ref{lem:point-width} returns a lattice point or a primitive
integral functional of bounded width. A narrow functional can be used
even if the fibre contains a lattice point.

For any transfer of $X\subseteq \pool$, an assignment $Y\in\{0,1\}^X$
at source $b$ gives the residual weight and strict allowance
\begin{equation}\label{eq:deep-original-residual}
    t'=t_b-A_XY,\qquad s'=s_b-c_X^{\mathsf T}Y.
\end{equation}
At each retained $t'$ keep the greatest $s'$ and a predecessor $(b,Y)$
attaining it. For the trial, let $\pi\in\partial f_{\pool}(t_v)$ be a
supporting price at the anchor, written as a row vector, and put $a=g_v$.
For a condition $D$, write $[D]$ for its zero-one indicator. The
\emph{normalized allowance} on a residual pool $R$ is
\[
    s'-\pi t'-m_R,\qquad
    m_R=\sum_{h\in R}\min\{0,c_h-\pi a_h\}.
\]
Call a retained trial residual \emph{high} when this allowance is at
least $a/4$. The price measures how much the remaining assignment can
spend above its preferred endpoints. The recorded allowance $s'$ always
uses the original costs of the labels.

\begin{lemma}[Deep-target alternatives and their residuals]\label{lem:deep-reduction}
Write $P=P_{\pool}$, $r=\rank \pool>0$ and $S_b=Q_b\cap H_wP$.
Suppose each source $b$ in the group passes the lattice, fractional
domain and positive-gap tests and satisfies $2KP\subseteq Q_b$.
The group includes an actual maximum-gap source $v$ and obeys
$g_b\le g_v$, $t_b-t_v\in\gamma S_v$, $Q_b\subseteq C_pQ_v$ with
$0\le\gamma\le10^{-5}$ and $1\le C_p\le2$. Under the scale and
reserve hypotheses below, the procedure returns one of four outcomes.
\begin{enumerate}
\item \emph{Empty trial.} If no trial residual survives the filters,
no source in the group has a strict binary solution.
\item \emph{Lattice restriction.} If the trial retains residuals and
none is high, it identifies a proper full-rank sublattice
$\Gamma\subsetneq\Lambda_{\pool}$. Put $R=\{h\in \pool:a_h\in\Gamma\}$.
A fresh transfer of $X=\pool\setminus R$ from the original sources gives
the queries $(t',s')$ of \eqref{eq:deep-original-residual} on $R$.
Each retained $t'$ belongs to $\Gamma$, and $\Psi(R)\le\Psi(\pool)/2$.
\item \emph{Rounding in a high fibre.} Choose one high trial residual
$(t',s')$. If the point-or-width procedure returns a lattice point in
its fibre, rounding and a disjoint reserve subset give a binary selection
of weight $t'$ and cost strictly below $s'$ on the trial pool. Its
predecessor supplies a strict witness at the attaining source $b$.
\item \emph{An integral height above each old residual.} If the procedure
returns a narrow integral functional on the high fibre, it gives one
common pool $M'$ and integer heights $\ell_h$ for its labels. Transfer
$X=\pool\setminus M'$ in the old coordinates. For each old residual
$(t',s')$, solve two linear programs for an interval $[\underline H(t'),\overline H(t')]$.
The lifted columns and candidate queries are
\[
    (a_h,\ell_h)\quad(h\in M'),\qquad
    \bigl((t',j),s'\bigr)\quad
       \bigl(j\in[\underline H(t'),\overline H(t')]\cap\Z\bigr).
\]
An empty interval gives no candidates. The interval contains the height
of every strict completion and at most $\lfloor256W\rfloor+1$ integers.
The lifted instance has rank $r+1$ and normalized volume at most
$2(r+1)W\Psi(\pool)/\nu$. The union of its child buffers has at most
$\lfloor256W\rfloor+1$ heights above each old lattice point.
\end{enumerate}
In either recursive case the group has a strict witness exactly when
some retained child does. In case~2, combine the child's bits with the
recorded $Y$. In case~4, project away the extra row and make the same
combination.

The buffer charges use the following additional information. For a
buffered child point $y$ in case~2 and every $p\in\partial f_R(y)$,
$\Gamma$ is the canonical core lattice for a threshold on the costs
$|c_h-pa_h|$ in $\pool$. If $e_h(p)=[pa_h>c_h]$, then $u=y+A_Xe_X(p)$
lies in the buffer of an attaining parent source $b$ with margin
\begin{equation}
 u-t_b\in(\varepsilon_i-\lambda)Q_b\cap(H_{b,i}-\lambda H_w)P.
 \label{eq:deep-raster}
\end{equation}
In case~4 one fixed integral translation sends the old projection of
each buffered child point to a point $u$ satisfying
\eqref{eq:deep-raster} at its own attaining source.

The hypotheses on the scales are $k_0\ge\nu$, $\kappa=3k_0$,
$J>\log_2\Psi(\pool)$ with $J\ge r$, $E=(260+6J)k_0$,
$K\ge10^6(J+1)E/\lambda$, $H_w\ge2K$, $0<\lambda<10^{-5}$ and
$\varepsilon_i\le10^{-5}$. The buffer widths decrease by at least
$4\lambda$ and $2\lambda H_w$ on an edge, respectively, and
$H_{b,i}\le\varepsilon_i H_w$. Take $W$ to bound the width returned by
Lemma~\ref{lem:point-width}. Write $q$ for the rank bound parameter of the reserve theorem. The cheap
core constructed in the proof must satisfy the sumset hypothesis of
Theorem~\ref{th:reserve}, with each of its two
label budgets bounded by $k_0$.
\end{lemma}

\begin{proof}
\emph{Cost normalization and cheap labels.}
For the supporting price $\pi$ at $v$ define
\[
 e_h=[\pi a_h>c_h],\quad \sigma_h=1-2e_h,\quad
 \bar a_h=\sigma_ha_h,\quad d_h=|c_h-\pi a_h|.
\]
With $m_Y$ as above for $Y\subseteq \pool$, the change $x_h=e_h+\sigma_h z_h$ gives
$c_Y^{\mathsf T}x_Y-\pi A_Yx_Y-m_Y=\sum_{h\in Y}d_hz_h$.
Let $\bar t_v=t_v-A_{\pool}e_{\pool}$. Optimality of $\pi$ gives
$f_{\pool}(t_v)=\pi t_v+m_{\pool}$. A strictly affordable selection at $b$ has
normalized cost below $a_b=s_b-\pi t_b-m_{\pool}$. The one-sided allowance
inequality gives $0<g_b\le a_b\le(1+2\gamma)a$. At $\gamma=0$ the two
centres coincide and $a_b=g_b$. On a residual pool
$Y$ the normalized allowance of an old query $(t',s')$ is
$s'-\pi t'-m_Y$, so keeping the greatest original allowance at fixed
weight preserves this order.

Use the budget $b_0=a/32$, cheapness threshold $\theta_0=a/(128k_0)$,
and $P_{\mathrm{ref}}=S_v/K\supseteq P$. Let $\mathcal T_Y(b')$ be the
projected signed weights $\sum_{h\in Y}\bar a_hz_h$ of fractional box assignments on
$Y$ of normalized cost at most
$b'$. For $Y$ containing all labels with $d_h\le\theta$,
$\theta\ge\theta_0$, the following inclusion holds~\cite[Lemma~8.1]{cmzo}
\[
 \bar t_v+\zeta Q_v+[(\xi-\zeta)K-2\xi a/\theta]P_{\mathrm{ref}}
        \subseteq\mathcal T_Y(2\xi a)\qquad(0\le\zeta\le\xi\le1)
\]
whenever the bracketed radius is nonnegative. Indeed, for any $u\in Q_v$
the two fractional witnesses at $t_v\pm u$ have total normalized cost
at most $2a$. Mix the positive witness in proportion $\xi$ with a
zero-cost optimum at the anchor. This proves
$\bar t_v+\xi Q_v\subseteq\mathcal T_{\pool}(2\xi a)$. The total fraction
on labels outside $Y$ is at most $2\xi a/\theta$. Dropping those
labels places the last body inside
$\mathcal T_Y(2\xi a)+(2\xi a/\theta)P$. Compare support functions
and use $P\subseteq P_{\mathrm{ref}}$ and $KP_{\mathrm{ref}}\subseteq Q_v$
to obtain the displayed inclusion.

We can also prescribe endpoints on $j$ labels of $Y$ provided $j$
does not exceed the remaining radius. If $D_0$ is their index set and
$p_0$ their prescribed signed weight, then
\[
  \mathcal T_Y(2\xi a)
  \subseteq p_0+\mathcal T_{Y\setminus D_0}(2\xi a)+jP.
\]
The same support-function comparison reduces the radius by $j$ and
counts only the cost of the unfixed labels. For deletion set $p_0=0$.

A related bound controls every partial sum of the signed deviations
on a removed pool $X$~\cite[Lemma~8.2]{cmzo}. If at most $j$ labels
of $X$ have $d_h\le\theta_0$, the total fraction used on the others
by any assignment of normalized cost below $a_b$ is at most
$a_b/\theta_0$. Thus every partial sum belongs to
$[128(1+2\gamma)k_0+j]P\subseteq(E/2)P$ for
$j\le\kappa J+k_0$. We call such partial sums the drift.

\emph{A canonical lattice and a reserve.}
For a price $p$, let $L_p(\theta)=\{h\in \pool:|c_h-pa_h|\le\theta\}$.
Write $\mathcal R_\kappa(Y)$ for the largest subpool of $Y$ whose
lattice survives deletion of any set of at most $\kappa$ labels, and
$G_{\pool}(p,\theta)=\operatorname{lat}\mathcal R_\kappa(L_p(\theta))$.
Call a pool with this deletion property \emph{resilient}. A union of
resilient pools is resilient, as the survivors of each still generate
its original lattice. Thus the largest such subpool exists and is
monotone under inclusion. It contains every label of $Y$ whose column
belongs to its lattice, since adding such a label preserves resilience.

For clarity, we describe the construction of
\cite[Lemmas~9.2--9.3]{cmzo} with its dimension dependence.
Suppose $Z(Y)$ contains a translate of $uP$ with $2u>\kappa(J+r)$.
For $Y=L_\pi(\theta)$, $\theta\ge\theta_0$, take
$u=K/128-2k_0$ by the depth estimate at $(\xi,\zeta)=(1/128,0)$.
Changing signs only translates the zonotope. The stated scales
ensure the strict width inequality.

Starting with $Y$, delete at most $\kappa$ labels whenever this
strictly decreases the lattice, then restore every label of $Y$ in
the new lattice. Every resilient subpool survives this operation,
since its remaining labels generate its lattice. A full-rank decrease
at least doubles the index in $\Lambda_{\pool}$, which is at most $\Psi(\pool)$
by Lemma~\ref{lem:normalized-volume}. There can be at most $J$ such
steps. Rank is preserved even if up to $\kappa r$ further labels are
temporarily removed. Otherwise a nonzero functional $p$ annihilating the
survivors would give width at most $\kappa(J+r)h_P(p)$ on $Z(Y)$,
contradicting the lower bound $2u h_P(p)$.

To find a permissible deletion, extract $\kappa+1$ disjoint actual
bases successively, using the rank guarantee. For each basis, enumerate
the characters of the current lattice modulo its basis lattice by
Smith normal form. A character nontrivial on between one and $\kappa$
labels identifies a valid deletion. Conversely, if a deletion is
possible, some extracted basis avoids it. A nontrivial character of
the quotient by the surviving lattice then occurs among the characters
tested for this basis and detects only deleted labels. At termination
the remaining pool is therefore the canonical core. It has full rank
and omits at most $\kappa J$ labels of $Y$. Each quotient has order
at most $\Psi(\pool)$, so there are at most
$(\kappa+1)(J+1)\Psi(\pool)$ scans of column types with multiplicities.
Each test per type uses polynomial bit time by normal forms and rank
cuts.

The full-rank lattices $G_{\pool}(\pi,\theta)$ form a nested chain of indices
at most $\Psi(\pool)$. Find one of the $J+1$ equal subdivisions
$[\theta_-,\theta_+]$ of $[\theta_0,2\theta_0]$ for which its two
endpoint lattices agree, and call this lattice $\Gamma$. Every strict
change at least halves the index, so testing $J+2$ endpoints suffices.
Apply Theorem~\ref{th:reserve} in signed weights
to the lower-endpoint core. Call the outliers $O$, reserve $B_0$ and
remainder $M$, with $|O|,|B_0|\le k_0$. Removal of $O\cup B_0$ preserves
$\Gamma$ by resilience. Its positive rank rules out the all-outlier
outcome. Let $\Lambda$ be the lifted lattice, $u_h$ the lifts,
$Fu_h=\bar a_h$, and $z_*\in\Lambda$ the reserve centre. Put $b_*=Fz_*$.
The remainder generates $\Lambda$, so $F\Lambda=\Gamma$. Throughout this
argument zero old columns have been optimized independently.
Every remainder label has normalized cost at most $2\theta_0\le b_0/(2\nu)$.
Every reserve subset has normalized cost at most $2k_0\theta_0=a/64$.

\emph{Cases 1 and 2. The trial and the lattice restriction.}
For each of the transfers below, start each source $b$ at index
$t_b-t_v$ with allowance $s_b-c_X^{\mathsf T}e_X$. A flip of label
$h\in X$ subtracts $\bar a_h$ from the index and $\sigma_h c_h$ from
the allowance. For an assignment $Y$ on $X$, the final index and target are
\[
 z=t_b-t_v-A_X(Y-e_X),\qquad t'=t_v-A_Xe_X+z.
\]
Keep the greatest allowance and its predecessor at every index after
each update. This rule works across sources because the residual
target depends only on the final index. Whenever a final entry passes
the positive-gap test, its recorded assignment extends to a strictly
affordable \emph{fractional} assignment at its source. Consequently the
drift estimate applies to every such entry, even before we know whether
it has an integral completion.

First transfer $X_0=\pool\setminus(B_0\cup M)$, recording
the attainable removed assignment and source of greatest remaining
original allowance at each residual weight. We can clip the transfer to $4S_v$.
Indeed $X_0$ has at most
$\kappa J+k_0$ cheap labels, so every required prefix lies in
$\gamma S_v+(E/2)P\subseteq4S_v$ by the drift bound. A retained pair is always
realized by actual removed
bits. Filter residuals by $\Gamma$, fractional domain and strictly
positive gap. If none survives, no group source is solvable. Otherwise
a surviving residual with normalized allowance at least $a/4$ supplies
a high centre. Choose any such residual. If none is high, $\Gamma$ is
proper. Indeed, if $\Gamma=\Lambda_{\pool}$, the actual anchor's all-preferred
removed bits yield signed residual $\bar t_v\in\Gamma$ with allowance
$a$. Depth at $(1/128,0)$ after removing at most $\kappa J+k_0$ cheap
labels puts it in $\mathcal T_{B_0\cup M}(b_0/2)$, so it survives, as
does any dominating residual. This is the trial of
\cite[Lemma~9.7]{cmzo}. Including the actual anchor supplies this feasible trial.
For a proper sublattice take $R=\pool|_\Gamma=\{h\in\pool:a_h\in\Gamma\}$
and repeat the transfer from the original group on $X=\pool\setminus R$.
The drift from the preferred endpoints still
lies in $(E/2)P$. The restriction contains the lower-endpoint core,
so its lattice is $\Gamma$ and its normalized volume is at most half the
parent's. Transfer and dominance preserve exactly the disjunction of
strict feasibility on this group.

For a buffered point $y=t_b-A_XY+z$ of an attaining restored residual,
$Y$ denotes the actual removed bits and
$z\in\varepsilon_{i+1}Q_b\cap H_{b,i+1}P$ by extending both fractional
witnesses with $Y$. Drift at $\pi$ is in $(E/2)P$. Put
$\zeta=\gamma+C_p\varepsilon_i$ and
$q_{\mathrm{col}}=16(J+1)k_0$. Depth at $\xi=1/64$ after deleting the at
most $\kappa J$ lower-endpoint cheap labels outside $R$ gives
\[
 0\le f_R(y+d)-\pi(y+d)-m_R\le b_0\qquad(d\in q_{\mathrm{col}} P).
\]
Indeed $y-A_Re_R\in\bar t_v+\zeta Q_v+(E/2)P$, and
$(1/64-\zeta)K-4k_0-\kappa J\ge E+q_{\mathrm{col}}$. For any
$p\in\partial f_R(y)$, testing both displacements $\pm q_{\mathrm{col}}a_h$
gives $|(p-\pi)a_h|\le b_0/q_{\mathrm{col}}=(\theta_+-\theta_-)/4$ for
all $h\in \pool$. Thus the midpoint threshold at $p$ is sandwiched between
the endpoint threshold pools at $\pi$, giving
$G_{\pool}(p,(\theta_-+\theta_+)/2)=\Gamma$, as in
\cite[Lemma~9.4]{cmzo}. The only bits of $X$ whose preferred endpoint
can change have $d_h\le\theta_-$, at most $\kappa J$. Now
$A_X(Y-e_X(p))\in EP$. Since $2KP\subseteq Q_b$, $H_w\ge 2K$ and
$E/K\le\lambda$, the point $u=y+A_Xe_X(p)$ satisfies
\eqref{eq:deep-raster} at this very $b$. This holds independently of
which attaining predecessor is fixed before choosing $p$.

\emph{Case 3. Rounding in a high fibre.}
Fix a high residual $(t',s')$ and put $\pool_\circ=B_0\cup M$ and
$y_0=t'-A_{\pool_\circ}e_{\pool_\circ}$. The signed target for the reserve
and remainder is $y_0$. Define
\[
 \mathcal J_c=z_*+\{\textstyle\sum_{h\in M}u_hz_h:
           0\le z_h\le1,\ \sum_{h\in M}d_hz_h\le c\},\qquad
 \mathcal K=\mathcal J_{b_0}\cap F^{-1}(y_0).
\]
Its position satisfies $y_0\in\bar t_v+\gamma S_v+(E/2)P$.
Let $\mu=(1/128-\gamma)K-2k_0-2E$. The depth bound at
$(1/128,\gamma)$ after the cheap deletions shows that
$y_0+\mu P_{\mathrm{ref}}\subseteq\mathcal T_{\pool_\circ}(b_0/2)$.
Prescribing the reserve witness at $z_*$ gives
\begin{equation}
 y_0+(\mu-k_0)P_{\mathrm{ref}}\subseteq F\mathcal J_{b_0/2}.
 \label{eq:deep-depth}
\end{equation}
One may also prescribe any $\nu$ remainder endpoints and keep $y_0$
in the projection, because $|B_0|+\nu\le2k_0\le\mu$. Adding their costs
uses at most another $b_0/2$.

The trial filter gives $y_0\in\Gamma=F\Lambda$. Normal forms identify
its lattice fibre as a translate of the saturated kernel lattice.
The body $\mathcal J_{b_0}$ has full dimension in the lifted space
because $M$ spans and sufficiently small positive coefficients cost
less than $b_0$. By \eqref{eq:deep-depth}, $y_0$ is interior to its
projection, so $\mathcal K$ has full relative dimension in the affine
kernel. In dimension zero its single point is integral. Otherwise
apply the point-or-width procedure of Lemma~\ref{lem:point-width} there.
At a returned lattice point $z$, minimize remainder cost at lifted target
$z-z_*$ and take a vertex. The fractional columns at a vertex are
independent because a dependence would permit a two-sided feasible
perturbation. With implicit lists, realize the optimal counts by cheapest
prefixes in each signed list, freeze their integral bits, and take a
vertex optimum on the remaining fractional bits. The floor error
$e=z-z_*-\sum_hu_h\lfloor z_h\rfloor$ is integral and lies in the sum
of at most $q-1$ fractional remainder segments. The common symmetric
parallelepiped of Theorem~\ref{th:reserve}
therefore puts $e$ in its filled dilation. Decode a reserve subset with
sum $z_*+e$. Together with the disjoint floored remainder it reaches
$y_0$ in signed old coordinates at normalized cost at most
$b_0+a/64=3a/64<a/4$. Undoing the sign changes gives weight $t'$
and original cost below $s'$ since the trial residual is high.
The trial predecessor supplies the remaining bits at its source.

\emph{Case 4. The added row.}
In the other outcome extend the nonzero kernel functional to an integral
$\psi$ on $\Lambda$ by saturation. Its width on $\mathcal K$ is at most
$W$. Minimize $\psi$ on $\mathcal K$, with an old weight multiplier
$\beta'$ and a cost multiplier $\vartheta\ge0$, and set
$\omega_h=\psi(u_h)-\beta'\bar a_h+\vartheta d_h$,
$e'_h=[\omega_h<0]$. At every feasible representation the excess over the
minimum equals
\[
 \sum_{h\in M}|\omega_h||z_h-e'_h|
        +\vartheta\bigl(b_0-\textstyle\sum_{h\in M}d_hz_h\bigr)
       \le W.
\]
This is the box-dual identity of \cite[equations~(10.5)--(10.6)]{cmzo}.
A half-budget representation gives $\vartheta\le2W/b_0$.
Prescribe the opposite endpoints on the $\nu$ labels of largest
$|\omega_h|$, breaking ties by label. The preceding depth guarantee gives
a feasible representation, so the sum of those $\nu$ absolute values is
at most $W$. Write $M'$ for the remaining labels. Each one satisfies
$|\psi(u_h)-\beta'\bar a_h|\le W/\nu+(2W/b_0)d_h\le2W/\nu$.
The permanent columns in the original orientations are
$(a_h,\ell_h)$ with $\ell_h=\sigma_h\psi(u_h)$. Since $M'$ still spans the lifted space and
$\psi|_{\ker F}\ne0$, their rank is $r+1$. The lattice is contained
in $\Lambda_{\pool}\times\mathbb Z$. The determinant-one shear subtracting
$\beta'$ of the old rows places the new hull in
$P\times[-2W/\nu,2W/\nu]$, giving the asserted normalized-volume factor.

\emph{A common height interval.}
Transfer $X=\pool\setminus M'$ in old weights for all group sources, retaining
original allowances and actual predecessors. Its extra $|B_0|+\nu$ labels
add at most $2k_0$ to the previous drift bound. All required prefixes lie
in $EP$, so a common clipped window of radius $4S_v$ again suffices.
Keep old residuals on the old column lattice and of positive old
fractional gap. At a retained old weight $x$, take the minimum and maximum
of $\sum_{h\in M'}\ell_h\xi_h$ over the rational polytope
\[
 0\le\xi_h\le1,\qquad A_{M'}\xi=x,\qquad
 c_{M'}^{\mathsf T}\xi-\pi x-m_{M'}\le U,\qquad U=4a=128b_0 .
\]
These optima give $\underline H(x),\overline H(x)$ in the statement, with the interval empty
if the LP is infeasible. Try every integer height in the interval and
filter by lifted lattice membership, fractional domain and strictly
positive gap at the original residual allowance $s'$. A strict completion is
feasible for this LP because its full
normalized cost at its attaining source is less than $a_b<2a$.

To bound the interval take any such representation at a centre. The same
bound will also be needed at an old projection $x$ of a lifted child
buffer point. Indeed a buffer point is an $\varepsilon_{i+1}$-fraction
of a displacement in the projected epigraph body around the centre.
The opposite points at these scaled displacements also admit two
fractional witnesses with total original cost at most twice the centre
allowance, by convexity and the positive centre gap. Extend both by the
attaining removed bits and subtract the anchor price. Their old
displacements cancel and their full normalized costs sum to at most
$2a_b<4a$. All normalized costs and the removed costs are nonnegative,
so the positive-displacement witness on $M'$ has cost at most $U$.

For any of these old projections put
$y=b_*+x-A_{M'}e_{M'}$. With zero signed coefficients on the transferred
exceptional remainder labels every such representation determines a point
of $\mathcal J_U$ over $y$. Its permanent height differs from its
$\psi$-value by the fixed constant
$\sum_{h\in M'}e_h\sigma_h\psi(u_h)-\psi(z_*)$.
The attaining source displacement relative to $v$ is at most $\gamma S_v$,
the projected child-buffer displacement is in $C_p\varepsilon_i S_v$
by endpoint extension and clipping, and both removed drifts relative to
the common preferred endpoints lie in $EP$. Since $b_*\in k_0P$, comparison
with the high centre gives
\[
 y-y_0\in[(2\gamma+C_p\varepsilon_i)K+2E+k_0]P_{\mathrm{ref}}.
\]
The scalar assumptions imply $\mu-k_0\ge K/256$ and
$[(2\gamma+C_p\varepsilon_i)K+2E+k_0]/255\le K/256$.
By \eqref{eq:deep-depth} choose one half-budget point over the reflected
old target $y_0-(y-y_0)/255$. Mixing it in proportion $255:1$ with any
of the $U$-budget points over $y$ produces a point of $\mathcal K$ because
$(255 b_0/2+128b_0)/256<b_0$. Its $\psi$-width is at most $W$.
The fixed point used in the mixing is the same at this $y$, so the
width of all possible permanent heights over $x$ is at most $256W$.
This reflection is the common-strip argument of
\cite[Section~10.5]{cmzo}, applied here to the final common pool.

Finally $x=t_b-A_XY+z$ with
$z\in\varepsilon_{i+1}Q_b\cap H_{b,i+1}P$. The fixed translation
$u=x+A_Xe_X$ is at displacement $z-A_X(Y-e_X)$ from $t_b$, and
$A_X(Y-e_X)\in EP$. Deepness at this source and the two decrements imply
\eqref{eq:deep-raster}. Distinct old projections have distinct images,
and the height bound counts all possible preimages of each. The recorded
removed assignments and permanent row orientations reconstruct the old
weights and original costs on a successful branch.
\end{proof}

\section{The algorithm}\label{sec:params}

\subsection{From the input box to a strict-threshold call}\label{sec:window}

First reject empty intervals. Let $U_i=u_i-\ell_i$. For a real number $y$ in the
interval of $f_i$, let $\widetilde f_i(y)$ be its linear interpolation. A variable
of width $U_i$ is the sum of $U_i$ unit choices above its lower bound. Assign the
choices the successive forward differences of $f_i$, in nondecreasing order. At a
fixed integral count the cheapest choices form a prefix. At a fractional count take
a prefix and a fraction of the next choice. These have value $f_i$ and $\widetilde
f_i$, respectively, up to the constant $f_i(\ell_i)$. Thus optimizing the expanded
box, integrally or fractionally, gives precisely the corresponding optimization over
counts. For a linear cost $c_i x_i$, use the constant marginal $c_i$.

The decision algorithm starts at target $b-A\ell$ and subtracts the fixed cost
$C_0=\sum_i f_i(\ell_i)$ from the objective threshold. At count $z$, replacing any
$z$ chosen labels of variable $i$ by its first $z$ preserves the weight and can only
lower the cost. Thus a strict threshold is attainable in the label instance exactly
when it is attainable in the original box. Keep the full list implicitly. An
interval of original label indices $[p,q]\subseteq[1,U_i]$ has count $q-p+1$ and
total cost
\[
             f_i(\ell_i+q)-f_i(\ell_i+p-1).
\]
In particular, each list starts as one interval and splitting an original interval
takes a constant number of value evaluations. Lemma~\ref{lem:lists} gives access to
the surviving labels after recursive deletions.

Remove fixed coordinates after translating. For an original zero column, the
cheapest prefix is found by binary search on forward differences. Subtract its
incremental cost from the translated allowance and store its count. Equal weights
can have different marginal costs. Lattice membership and changes of lattice basis
use Hermite and Smith normal forms \cite{kb}.

To optimize, let $U_0=\sum_i U_i$ and let $M$ be the greatest
absolute first or last forward difference on a coordinate with $U_i>0$,
with $M=0$ if all widths vanish. Monotonicity of the forward differences
places every original feasible cost in
$[C_0-U_0M,C_0+U_0M]$. Test the strict allowance $C_0+U_0M+1$ for
feasibility. If the test fails, report infeasibility. Otherwise binary search for
the smallest successful
integer allowance $v+1$ and recover its witness. Each call subtracts the
fixed costs described above. The bit length of every threshold and the number of
calls are polynomial in $I$.

\subsection{Parameter choices}

The algorithm uses $\eta$ only to select the integer $k$ below. All constants
in the estimates are absolute. For $0<\eta\le1$, set
\[
 k=\lceil8/\eta\rceil,\quad T=km,\quad D=m+T,\quad q=D+1,\quad
 x_\Delta=\lceil\log_2\Delta\rceil,\quad Y=2+D+x_\Delta .
\]
Here $T$ bounds the number of row lifts, $D$ bounds the current rank,
and $q$ is the dimension parameter for the reserve construction.
Set $\Psi_0=m!\Delta^m$, $F_0=\lceil\log_2\Psi_0\rceil$ and
$J=F_0+D+2$. With sufficiently large absolute constants set
\begin{gather*}
 W=C_wq^4,\qquad N_*=\lceil C(q+1)^9\rceil,\qquad
 \nu=N_*\lceil\Delta^{1/k}\rceil,\\
 s_0=16(q+1)^3\nu,\qquad t_0=100q,\qquad
 G_*=\max\{2,\Psi_0[1000(q+1)t_0s_0]^D\},\\
 \mathcal B=2+q\lceil\log_2(q+1)\rceil+\lceil\log_2 G_*\rceil,\qquad
 k_0=\lceil q^{C_1}\nu\mathcal B^6\rceil,\qquad \kappa=3k_0 .
\end{gather*}
Here $C_w$ covers the width constant of Lemma~\ref{lem:point-width}, $C$ ensures the
inequalities in Lemma~\ref{lem:activation}, and $k_0$ dominates each of the two
label budgets in Theorem~\ref{th:reserve}. Put $E=(260+6J)k_0$ and
$P_*=10(J+m+2T+2)$. Depth $i$ counts every edge from the root, including lattice
restrictions. Use
\begin{align*}
 \alpha&=1/(10^7(D+1)), & h&=1/(10^4(D+1)^2),\\
 \omega&=\min\{h/100,\alpha/(10^4(D+1)),10^{-8}\}, & \lambda&=\omega/(10P_*),\\
 \varepsilon_i&=2\omega-4i\lambda, & H_{b,i}&=\varepsilon_i H_w/2 .
\end{align*}
For $i\le P_*$ the two accounting radii have decrements $4\lambda$ and $2\lambda
H_w$, and $\omega\le\varepsilon_i\le2\omega$. Choose
$K=\lceil10^6(J+1)E/\lambda\rceil$, $\rho_s=\lambda/(2(C+1)(D+1))$ with $C$ covering
the section comparison in Lemma~\ref{lem:cover}, and
$B=\lceil100(D+1)^3/\rho_s\rceil$. Write $b=1/(4k)$ and set
\[
 s=2+\left\lceil\frac{\log(2+F_0+D\log_2 B)}{\log(1+b)}\right\rceil,
 \qquad H_w=Dg_0B^s .
\]
Use $g_0\ge\max\{1/h,100(D+1)^2/\rho_s,10DK\}$. Starting at this lower bound, double $g_0$ until
\begin{equation}\label{eq:growth-choice}
 (g_0/(2DK))^{3/(4k)}\ge 100 C_{1/k} C_{\mathrm{thin}} A_{\mathrm{cov}},
 \qquad C_z=(1-2^{-z})^{-2},
\end{equation}
where $A_{\mathrm{cov}}$ is the upper bound in Lemma~\ref{lem:cover} evaluated at
the current $H_w$. Keep the small rational radii as given. Integer thresholds may be
rounded upwards with fixed slack, and the tests may use rational upper bounds for
logarithms. Equivalently $s$ can be found by comparing rational powers of $1+b$ to
an integer upper bound for $2+F_0+D\log_2 B$.

For the integer scale computations use bit lengths as upper estimates for
logarithms, and $4k^2$ as an upper estimate for $C_{1/k}$. Indeed
$1-2^{-1/k}\ge 1/(2k)$ by concavity of $1-2^{-x}$ on $[0,1]$.
Integer powering and binary search give $\lceil\Delta^{1/k}\rceil$
exactly. These choices give
\begin{equation}\label{eq:window}
 \begin{gathered}
 A_{\mathrm{cov}},\ \mathcal B,\ J,\ k_0/\nu,\ K/\nu,\ 1/\lambda,\ B
       \ \le\ Y^{O(1)}, \qquad s=O(k\log Y),\\
 \nu\le Y^{O(1)}\Delta^{1/k},\qquad
 g_0/K\le Y^{O(k)},\qquad H_w/\nu\le2^{O(k\log^2 Y)} .
 \end{gathered}
\end{equation}
To verify the bounds, $m!\le m^m$ gives $F_0\le 1+m\log_2 m+mx_\Delta$, and
$\log_2\nu=O(\log(D+2)+x_\Delta/k)$. Thus $\log_2G_*$,
$\mathcal B$, $J$, $k_0/\nu$, $K/\nu$, $1/\lambda$ and $B$ are
bounded by absolute powers of $Y$. The denominator $\log(1+b)$ is
$\Theta(1/k)$, giving the asserted number of scales.

It remains to check the doubling test, whose right side involves $H_w$.
At $g_0=K Y^{ck}$ with $c\ge1$ we have
\[
 \log_2 H_w\le O(x_\Delta/k+k\log^2 Y)+ck\log_2Y .
\]
The formula in Lemma~\ref{lem:cover} now gives $A_{\mathrm{cov}}\le(1+c)Y^{C_2}$
for an absolute $C_2$ independent of $c$. Since $2D\le Y^2$, the
left side of \eqref{eq:growth-choice} is at least
$Y^{3c/4-3/(2k)}$. A sufficiently large absolute $c$ meets the
initial lower bounds and passes the test even with the integer upper
estimates. The same bounds hold for a candidate between this trial and
twice its value, so the doubling procedure stops with
$g_0/K\le 2Y^{ck}$. Substituting this bound into $H_w=Dg_0B^s$
proves \eqref{eq:window}. The setup uses a polynomial in $Y$ and the
input bit length. In particular it uses the bit lengths of the large
radii when computing the parameters.

\subsection{A strict-threshold call}\label{sec:algorithm}
The root has the translated target and the single strict allowance obtained from the
marginal representation. In each batch the queries form a disjunction. Keep one
largest allowance and an attaining predecessor per target on an identical labelled
pool. A \emph{segment} starts at the root and at every face, thin or lift child.
Within a segment process proper restrictions by increasing relative depth, merging
identical restriction lattices before processing a layer. In start coordinates, the
lattice identifies the pool because the restriction keeps every segment-start label
whose weight belongs to that lattice. Keep those coordinates during restorations.
\begin{enumerate}[label=\textbf{\arabic*.}]
\item \textbf{Filter and separate faces.} Discard targets outside the column lattice
or zonotope and allowances $s\le f_{\pool}(t)$. In rank zero, choose the
negative-cost labels and test their cost at target zero. For a surviving boundary
target determine the minimal face of $Z(\pool)$, fix its transverse endpoints and
translate the query by their weight and cost. Make one child per occupied proper
face. Process the remaining interior queries by the following steps.
\item \textbf{Form groups.} Test $\pm2Ka_i\in Q_q$ for every current column type.
Classify $q$ as deep precisely when all tests pass. Use Lemma~\ref{lem:cover} within
the two classes. In a selected group process its assigned originals and its actual
maximum-gap anchor, all of which are eligible for that group.

\item \textbf{Transfer at a thin anchor.} Choose the scale
$g=g_{j-1}$ by Lemma~\ref{lem:thin}. Form the partition $E,R$ of
Lemma~\ref{lem:single-thin} and take a fractional optimum at $v$ with
cheapest prefixes on each cost list. Round to the nearest endpoints
with ties to zero. Run the shared table of Lemma~\ref{lem:shared-thin}
in $7S_v$ and filter its residual queries on $R$. These queries start
one new segment.
\item \textbf{Test a deep fibre.} Apply Lemma~\ref{lem:deep-reduction}
to the assigned sources and their anchor. Compute the supporting price
and an interval of cheapness thresholds with a common core lattice.
Construct the reserve and run the trial transfer on its specified
complement. Discard a group with an empty filtered trial. If the trial
has entries and none is high, transfer again from the original sources
on the exact complement of the full lattice restriction and pass the
resulting batch to the next layer of the segment. Otherwise choose a
high residual and run the point-or-width procedure. A lattice point
yields a strict witness by reserve repair. For a narrow functional,
transfer the reserve and exceptional labels in the old coordinates and
enumerate the integer heights in the LP interval for each old residual.
Filter these lifted entries and start a new segment.
\end{enumerate}

A feasible strict witness terminates the whole call. If all batches are exhausted,
the call rejects. The deep calculation uses complemented coordinates and a
supporting price. It stores each residual allowance in the original costs by
subtracting the actual removed choices. After a lift, apply Lemma~\ref{lem:reset} to
the surviving coordinates and store the reconstruction map. The same three filters
apply after every transfer or merge.

\subsection{Termination, correctness, and witness recovery}\label{sec:correct}

We first justify every use of the reserve theorem. Its input is a signed cheap core,
whose distinct repeated sums could otherwise require an uncontrolled dimension. A
new row changes the normalized volume and the lift counter on the same edge.
\begin{lemma}[Depth and reserve activation]\label{lem:activation}
All recursive paths have length at most $F_0+m+2T<P_*$. Every pool has rank at most
$D$, and every deep group meets the repeated-sumset cap and the budget conditions of
Theorem~\ref{th:reserve}.
\end{lemma}
\begin{proof}
Put $M_0=2(D+1)W$. Before a prospective lift after $a\le T$ earlier lifts, the rank
$r\le m+a\le D$ and, inductively,
\[
 \Psi(\pool)\le m!\Delta^m(M_0/\nu)^a .
\]
All subpool edges preserve the upper bound by Lemma~\ref{lem:normalized-volume}, and
a completed lift satisfies the volume estimate of Lemma~\ref{lem:deep-reduction}.
Take the spanner basis of the signed cheap core and adjoin zero to its support $U$.
In these coordinates the basis is the coordinate basis, $U\subseteq[-2,2]^r$, and
its lattice has at most $\Psi(\pool)$ cosets modulo $\Z^r$. Thus
$|s_0U|\le5^r\Psi(\pool)s_0^r$, and the structural input order $G_{\mathrm{in}}$ is
at most $G_*$. The core has full old rank by the depth and canonical-core argument
of Section~\ref{sec:deep}, before the reserve is invoked.

Choose the absolute constant in $N_*$ so that $N_*>M_0$ and $N_*^{T+1}>5^D q! m!
M_0^{T+1}$. This is possible since $M_0=O((q+1)^5)$, $D/(T+1)<2$ and
$(q+m)/(T+1)\le3$. Now $q-r+a\ge T+1$, while $(T+1)/k>m$. Hence
\[
 \nu^{q-r+a}\ge \nu^{T+1}>5^D q! m! M_0^{T+1}\Delta^m .
\]
It follows that $5^r q!\Psi(\pool)<\nu^{q-r}\le s_0^{q-r}$, giving
$|s_0U|<s_0^q/q!\le\binom{s_0+q}{q}$. Our choice of $k_0$ bounds both the outliers
and the reserve, and $G_{\mathrm{in}}\le G_*$ permits $\mathcal B$ in the structural
work estimate. A $(T+1)$st lift would make $\Psi(\pool')\le
m!\Delta^m(M_0/\nu)^{T+1}<1$, impossible. Proper lattice restrictions and equal-rank
thin transfers each halve $\Psi$, the latter by Lemma~\ref{lem:thin} and $g_0\ge
10DK$. These edges total at most $F_0$. Faces and other thin edges each lose rank,
so there are at most $m+T$ of them. Adding the lifts proves the depth bound. This
induction applies up to every prospective edge and hence also justifies the positive
accounting radii used to prove each reduction.
\end{proof}

\begin{proposition}[Strict feasibility and optimization]\label{prop:correct}
The decision call accepts exactly when some root selection has cost below the
supplied allowance. On acceptance it returns such a selection as counts in the
original lists. A polynomial number of calls proves Theorem~\ref{th:main} once the
work per call is bounded.
\end{proposition}

\begin{proof}
A lattice, zonotope or gap filter removes only queries with no strict
solution. The rank-zero check minimizes the cost at the sole possible
weight. Lemma~\ref{lem:faces} gives the equivalence on each
occupied face. Lemmas~\ref{lem:single-thin} and~\ref{lem:shared-thin}
give it for a thin batch, and Lemma~\ref{lem:deep-reduction} gives
it for all four outcomes of the deep trial. At each merge the recorded
predecessor attains the largest allowance on the identical remaining
pool. Every accepted path thus yields a witness, and from any solvable
batch some child succeeds unless the procedure returns a witness there.
Finite branching and Lemma~\ref{lem:activation} prove the equivalence
by induction.

Undo the coordinate changes and sign choices along the predecessor
chain and add the stored fixed coordinates. Count selected labels in
each original list and take the cheapest prefix of that count. This
preserves the weight and can only lower the cost. At the smallest
successful allowance $v+1$ the recovered cost is at most $v$ by
integrality. A smaller cost would have passed threshold $v$.
The bound on the number of calls in Section~\ref{sec:window} completes
the reduction to strict feasibility.
\end{proof}

\section{Lattice tools and construction of the reserve}\label{sec:reserve-construction}
The volume estimates below control both the depth of the recursion and
the work of a deep group. The reserve itself consists of actual labelled
items, so that its decoding operation recovers a solution in the input box.
\subsection{Volume, lattice counts, and the fibre test}

\begin{lemma}[Normalized volume, including rank loss]
\label{lem:normalized-volume}
Let \(r=\operatorname{rank}\pool>0\),
\(P_{\pool}=\operatorname{conv}\{\pm a_i:i\in \pool\}\), and
\(\Psi(\pool)=(r!/2^r)\operatorname{vol}_r(P_{\pool})/
\operatorname{covol}(\Lambda_{\pool})\). Set \(\Psi=1\) in rank zero.
Then \(\Psi(\pool)\ge1\), and every actual column basis has lattice
index at most \(\Psi(\pool)\). For a subpool \(R\) of the same rank,
\[
 \Psi(R)\le\frac{\Psi(\pool)}{[\Lambda_{\pool}:\Lambda_R]}.
\]
For a subpool of smaller rank, \(\Psi(R)\le\Psi(\pool)\).
With integral costs, an integral allowance and target in \(\Lambda_{\pool}\),
every positive fractional gap is at least \(1/\Psi(\pool)\).
Initially, for independent integer coordinate rows and coefficients
bounded by \(\Delta\), \(\Psi(\pool)\le r!\Delta^r\).
\end{lemma}
\begin{proof}
We give the argument of~\cite[Lemma~5.1]{cmzo} in our normalization.
The symmetric hull of a column basis $B$ has volume $2^r|\det B|/r!$
in orthonormal coordinates on the span. Since it lies in $P_{\pool}$,
the index $|\det B|/\operatorname{covol}(\Lambda_{\pool})$ is at most
$\Psi(\pool)$. For a full-rank subpool, use $P_R\subseteq P_{\pool}$ and
the index formula for covolumes.

If $R$ has rank $e<r$, complete its span by $r-e$ parent columns.
Starting from $P_R$, successively join the current body to each
completing column and its negative. Each double cone multiplies the
volume by twice the distance of the new column from the previous
span divided by the new dimension. The lattice generated by
$\Lambda_R$ and the completing columns multiplies its covolume by the
product of those distances. Hence the final body has normalized volume
$\Psi(R)$ in that lattice. Its inclusion in $P_{\pool}$ and the lattice index
give the claim, also for $e=0$.

At an optimal fractional vertex the free columns are independent.
Extend them to a column basis. By Cramer's rule in lattice coordinates,
the denominators of the free variables divide its index, so the same
holds for the fractional cost and the gap. This proves the positive-gap
bound. Initially, projection to independent coordinate rows preserves
normalized volume. The hull lies in $[-\Delta,\Delta]^r$ there, and
the integral lattice has covolume at least one.
\end{proof}

\begin{lemma}[The lattice folding bound used for window counts]
\label{lem:folding}
Let \(S\) be an origin-symmetric convex body in an \(r\)-space,
let \(t\in\Lambda\), and let \(b,c>0\). Then
\begin{equation}
 |(t+bS)\cap\Lambda|
 \le\lceil2b/c\rceil^r|(t+cS)\cap\Lambda|.
 \label{eq:folding}
\end{equation}
\end{lemma}
\begin{proof}
Translate $t$ to zero and partition $bS\cap\Lambda$ into congruence
classes modulo $k\Lambda$, where $k=\lceil2b/c\rceil$. Subtracting
one point of a class from every point of the same class and dividing
by $k$ injects it into $cS\cap\Lambda$. There are at most $k^r$
classes~\cite[Lemma~6.4]{cmzo}.
\end{proof}

\begin{lemma}[A lattice point or a narrow direction]\label{lem:point-width}
Let \(K\subset\mathbb R^d\), \(d\ge1\), be a nonempty bounded rational
polytope with LP access in affine lattice coordinates \(\mathbb Z^d\).
The point-or-width procedure returns either a lattice point in \(K\) or
a primitive integral functional of width \(O(d^4)\) on \(K\), in
deterministic \(2^{O(d)}\) time times an absolute polynomial in the
description and precision.
\end{lemma}
\begin{proof}
Find the affine hull by optimizing in directions perpendicular to the
span of the differences of the points found so far. If that hull is
proper, clear denominators of a nonzero rational normal and divide by
the gcd of its entries. This yields width zero, as in
\cite[Lemma~10.1]{cmzo}. Otherwise take a \(2\)-approximate barycentric
spanner of \(\{(x,1):x\in K\}\) using the LP optimization oracle
\cite[Proposition~2.4]{akspan}. Its \(d+1\) points project to a simplex
whose barycentric coordinates on \(K\) have absolute value at most two.
The LP may return projections of basic optimizers, so the simplex vertices
have polynomial bit length. In coordinates sending the simplex to
\(0,e_1,\ldots,e_d\), its barycentre has distance at least \(1/(d(d+1))\)
from every facet. Centring and scaling gives a rational matrix \(T\)
and a point \(o\) with
\[
 B_2^d\subseteq T(K-o)\subseteq 3d^2(d+1)B_2^d .
\]
Find \(w\in T\mathbb Z^d\) closest to \(To\) and test \(T^{-1}w\in K\).
If this test fails, \(\|w-To\|_2>1\), so the lattice covering radius exceeds one.
Euclidean transference bounds the length of a shortest nonzero dual vector
\(y\) by \(O(d)\) \cite{c:transference}. The integral functional \(T^{\mathsf T}y\)
therefore has width \(O(d^4)\) on \(K\). Divide by its coordinate gcd.
For either lattice search, scale the rational input, including the
target, by a common denominator of polynomial bit length.
Exact Euclidean closest- and shortest-vector searches have the stated
deterministic bit complexity \cite{c:mv}.
\end{proof}

\subsection{A labelled reserve for rounding}

For a finite set $U$ with $0\in U$, $sU$ consists of sums of $s$ elements with
repetition. For a multiset $R$ of labelled vectors, $\mathcal S(R)$ consists of sums
of subsets of its labels, each used at most once. Write $\operatorname{lat}(U)$ for
the lattice generated by $U$. The following spanner is used both in constructing the
reserve and in estimating volumes.
\begin{lemma}[Barycentric spanner, Awerbuch--Kleinberg]\label{lem:spanner}
A finite rational set $U$ spanning an $r$-space has a basis $V$ consisting of
members of $U$ such that $U\subseteq V[-2,2]^r$. It can be found in polynomial bit
time. If $U\subseteq K$ for a symmetric convex body $K$, then
$V[-2,2]^r\subseteq2rK$.
\end{lemma}
\begin{proof}
Starting with any column basis, replace a basis vector whenever this
more than doubles the absolute determinant. The number of replacements
is polynomial by the bit bounds on determinants. At termination
Cramer's rule gives the coordinate bound, as in
\cite[Proposition~2.4]{akspan}. The last inclusion follows by convexity
and symmetry.
\end{proof}

At a deep query the algorithm sets aside cheap labelled vectors before solving an
affine fibre problem. Their subset sums must realize every error made when a
fractional vertex in that fibre is rounded down. Chen, Mao and Zhang give the
common-progression and filling-reserve principle \cite[Theorem~4.2]{cmzo}. The
following bounded-rank construction also controls the bit cost of producing a
particular repair. This local cost will be charged to the buffer of the deep query.
\begin{theorem}[Constructive reserve under a repeated-sumset bound]\label{th:reserve}
Let $q\ge2$ and $\nu\ge1$ be integers, and set $s=16(q+1)^3\nu$ and $t=100q$. The
input consists of nonzero rational column types with binary multiplicities. Let
$U_*$ be their support together with zero, and suppose
\begin{equation} |sU_*|<\binom{s+q}{q}.\label{eq:sumset-cap}\end{equation}
Put $d=\dim\operatorname{span}(U_*)$ and let $V_*$ be the matrix of the
basis from Lemma~\ref{lem:spanner}. Write $V_*^{-1}$ for its coordinate
map on the input span. Set
$D_{\mathrm{in}}=[\operatorname{lat}(V_*^{-1}U_*):\mathbb Z^d]$, $P_0=1000(q+1)ts$,
$G_{\mathrm{in}}=D_{\mathrm{in}}P_0^d$. For any $\overline
G\ge\max(2,G_{\mathrm{in}})$, put $B_0=2+q\log_2(q+1)+\log_2\overline G$.
There is a deterministic partition into outliers $O$, reserve $B$ and remainder $M$.
For an absolute $c$,
\begin{equation}|O|\le q^c\nu B_0^3,\qquad |B|\le q^c\nu B_0^2.\label{eq:reserve-budgets}\end{equation}
Either all labels are outliers, or the algorithm returns a lattice $\Lambda$ of rank
$1\le r<q$, a symmetric parallelepiped $C$, a linear map $F$, and columns
$u_i\in\Lambda\cap C$ for $i\in B\cup M$ with $Fu_i=v_i$, the input column. Both $B$
and $M$ generate $\Lambda$ in their lifted coordinates. Deleting any $\nu$ or fewer
labels of $M$ preserves real rank. Equal and opposite input columns in $B\cup M$
lift to equal and opposite columns, respectively. The map $F$ is integral in lattice
bases and injective on $(q+1)\nu C\cap\Lambda$. For an explicitly computed
$z_0\in\Lambda$, the decoder returns actual reserve subsets for each requested point
in
\begin{equation}z_0+((q+1)\nu C\cap\Lambda)\subseteq\mathcal S((u_i)_{i\in
B}).\label{eq:reserve-filling}\end{equation}
Construction and two requested decodings together take
\begin{equation}(qB_0)^{O(q)}(1+\nu)G_{\mathrm{in}}\,\operatorname{poly}(\text{input
bit length})\label{eq:reserve-time}\end{equation}
deterministic bit operations, with absolute polynomial degree. Counts in the output
refer to actual input labels. The empty input returns the empty partition.
\end{theorem}

\begin{proof}
All tests on a repeated sumset use distinct sums. All insertions into a reserve
block debit the multiplicity of a particular type by one.

\paragraph{Growth and preservation of the lattice.}
When $0\in U$ and $|sU|<\binom{s+q}{q}$, write $|jU|=\binom{j+\beta_j}{j}$. The
theorem of Eliahou and Mazumdar \cite[Theorem~4.4]{c:em} gives
$\beta_{j+1}\le\beta_j<q$ for $j\ge s$. For $n\ge j\ge s$ it follows that
\begin{equation}
 |nU|/|jU|\le\prod_{i=j+1}^{n}(1+\beta_j/i)\le(n/j)^q.\label{eq:growth}
\end{equation}
Let $0\in U\subseteq U_0$ and assume $|sU|\ge3|sU_0|/4$, with the cap holding for
$U_0$. For $h=\lfloor s/(4q)\rfloor\ge s/(8q)$ we have
\begin{equation} hU_0\subseteq sU-sU.\label{eq:reserve-overlap}\end{equation}
Indeed $sU$ and $w+sU$ for $w\in hU_0$ both lie in $(s+h)U_0$, of size at most
$e^{1/4}|sU_0|<2|sU|$. Intersecting them proves the inclusion, and $U$ generates the
original lattice since $U_0\subseteq hU_0$.

\paragraph{Choosing lifted coordinates.}
Each phase starts with the live columns in the same normalized coordinates
$V_*^{-1}v_i\in[-2,2]^d$. Its baseline is $M_0=|sU_{\mathrm{start}}|$
on the zero-padded live support. Let $e$ be the dimension of its span.
Choose $e$ coordinate rows independent on this span and denote the
resulting isomorphism onto $\mathbb R^e$ by $\pi$.
In the current rank $r$ take an actual basis $V$ by
Lemma~\ref{lem:spanner}. Use the finite group $H=\operatorname{lat}(U)/V\mathbb
Z^r$. For a character $\chi$ of $H$, let $R_\chi(u)\in[-1/2,1/2)$ be its principal
argument in turns. Put $\delta=1/100$. Test whether a nontrivial $\chi$ satisfies
$|R_\chi(u)|\le\delta/(ts)$ for every generator. If so, append the rational row
$R_\chi$ to the retained original and previous character rows and repeat the test in
a new actual basis. The row vanishes on $V$ and is nonzero on some generator. Thus
rank rises. Equal $s$-sums in the preceding rows differ in the new coordinate by an
integer of absolute value at most $2\delta/t<1$. Projection bijects the old and new
$s$-sums on every subset of the support. At rank $q$, at least $\binom{s+q}{q}$
distinct sums would be supplied by $q$ independent columns and zero. Consequently
the ranks are below $q$ and this loop terminates.

In the final test, every class of $H$ has a representative in $k_*U$ for
$k_*=O(qts\log(2|H|))$. To see this, put $A=tsU$, $D'=qtsU$ and $Y=A+D'$. By
\eqref{eq:growth}, $|Y|/|D'|\le(1+1/q)^q<3$. Let $\mu$ be the image in $H$ of
uniform measure on the distinct points of $Y$. The translation estimate of Sanders
\cite[proof of Proposition~10.2]{c:structure} gives for $a,a'\in A$
\[
 |1-\chi(a-a')|^2\le 8(|Y|/|D'|)(1-|\widehat\mu(\chi)|).
\]
Indeed, choose the unit phase $c$ minimizing $\sum_{y\in
Y}|\chi(y)-c|^2=2|Y|(1-|\widehat\mu(\chi)|)$. Compare the two translates $a+D'$ and
$a'+D'$ termwise using $|z-z'|^2\le2(|z-c|^2+|z'-c|^2)$. If
$|\widehat\mu(\chi)|>1-\delta^2/2$, taking $a=ju$, $a'=0$ shows
$|R_\chi(ju)|\le\delta$ for $0\le j\le ts$, using $4|R_\chi(ju)|\le |1-\chi(ju)|$.
Successive arguments add without wrap since $3\delta<1$. Hence
$|R_\chi(u)|\le\delta/(ts)$ for all $u$. The final test excludes this for nontrivial
$\chi$. Set $j=20000(1+\lceil\log_2|H|\rceil)$, so
$(1-\delta^2/2)^j\le e^{-j/20000}\le 1/(2|H|)$.
Fourier inversion gives $|\mu^{*j}(v)-1/|H||<1/|H|$ for each class $v$. Since
$jY=j(q+1)tsU$, we can take $k_*=j(q+1)ts$.

\paragraph{Local index through all lifts.}
Keep each character row in its raw scale. Project the entire normalized
input lattice onto the same $e$ coordinate rows used to define $\pi$.
Its image contains $\mathbb Z^e$ with index at most $D_{\mathrm{in}}$,
since coordinate projection induces a surjection on the quotients by
the coordinate integer lattices. The sublattice generated by the surviving types
consequently has covolume at least $1/D_{\mathrm{in}}$. Each appended row projects
the new lattice onto the preceding lattice, with vertical kernel a nonzero subgroup
of $\mathbb Z$ because the last row modulo one is the character of the preceding
rows and the rank increased. Covolume is therefore multiplied by an integer at least
one. In the retained raw rows every actual basis determinant is at most
$r!2^e(\delta/(ts))^{r-e}$ by determinant expansion. At every test, in the
coordinates of the chosen actual basis,
\begin{equation}
 D_{\mathrm{cur}}P_0^r\le q^{O(q)}G_{\mathrm{in}},\qquad
 D_{\mathrm{cur}}=[\operatorname{lat}(U):\mathbb Z^r].\label{eq:local-index}
\end{equation}
Indeed the determinant bound times $D_{\mathrm{in}}P_0^r$ has $P_0^e\le P_0^d$, and
$P_0\delta/(ts)=1000(q+1)\delta$. In particular $\log(2D_{\mathrm{cur}})=O(B_0)$.

\paragraph{Selecting actual labels.}
Use the final basis throughout this phase. Its starting support $U_0$ lies in
$C=[-2,2]^r$, contains the coordinate basis and generates a lattice
$\Lambda_0\supseteq\mathbb Z^r$. Set $Q=2(q+1)\nu$, $R=16r(Q+1)$ and
$W=[-R,R)^r\cap\Lambda_0$. Each $w\in W$ is represented modulo $\mathbb Z^r$ by
$a\in k_*U_0$, so $w-a$ has integral coordinates of magnitude at most $R+2k_*$.
Consequently $w$ has a signed $U_0$-word of length at most $n_0=k_*+r(R+2k_*)$.
Throughout a phase the live support $U$ must satisfy $|sU|\ge3M_0/4$. Test this each
time a type is exhausted, before accepting a block. Split the positive and negative
letters in the signed word into pieces of length at most $h$. By
\eqref{eq:reserve-overlap}, each piece is a difference of two $s$-sums from $U$.
Thus $w$ has a signed $U$-word of length at most $L_0/8$, where
\[
 L_0=16s(\lceil n_0/h\rceil+2)=O(q^4sB_0).
\]
This representation is only needed for counting.

Start a block with its labelled subset support $S=\{0\}$. While some live $u$ has
$|(S+u)\setminus S|>|S|/L_0$, choose a maximizing type, debit one label, and replace
$S$ by $S\cup(S+u)$, storing a predecessor for each newly reached point. If the
live-support test fails, send all labels collected in this phase to $O$ and restart
on the remaining original labels. If none remain, return the all-outlier outcome. A
completed block has translation boundary at most $|S|/L_0$ for every still-live
generator.

After $n\ge1$ greedy additions, $\exp(n/(2L_0))\le |S|\le M_0\max(1,n/s)^q$, by
growth at each step, padding and \eqref{eq:growth}. The upper bound contradicts the
lower bound at $n=\lceil c_1 q L_0 B_0\rceil$ for sufficiently large absolute $c_1$,
since $\log M_0=O(B_0)$ and $q\log(n/s)=O(q\log(q B_0))$ at that index. The former
follows from $M_0\le |sU_*|\le D_{\mathrm{in}}(4s+1)^d\le G_{\mathrm{in}}$. Hence
each block, even if interrupted, uses at most
\begin{equation}n_{\mathrm{block}}\le q^{O(1)}\nu B_0^2.\label{eq:block-length}\end{equation}

\paragraph{Why two blocks fill the rounding window.}
Collect two disjoint completed blocks with supports $S_1,S_2$. Let $U$ be the live
support after both, so both translation-boundary inequalities hold for $U$.
Reversing a letter preserves the size of the one-sided boundary of a finite set and
boundaries are subadditive under composition. Thus for each $w\in W$ at least
$7|S_i|/8$ choices $x\in S_i$ have $x+w\in S_i$. By averaging take $x_i\in S_i$ for
which $T_i=\{w\in W:x_i+w\in S_i\}$ has size at least $7|W|/8$. For any
$y\in[-Q,Q]^r\cap\Lambda_0$, $W\cap(y-W)$ contains the lattice points of the
half-open cube $[-R+Q+1,R-Q-1)^r$. Every half-open cube of integer side contains the
same number of sites in each coset of $\mathbb Z^r$, so the intersection contains at
least $(1-(Q+1)/R)^r|W|\ge15|W|/16$ points. Removing the offsets with $w\notin T_1$
or $y-w\notin T_2$ costs at most $|W|/4$. Hence $x_1+x_2+y\in S_1+S_2$. The supports
come from disjoint actual labels, proving the filling assertion at $z_0=x_1+x_2$.
The surviving types generate $\Lambda_0$ by \eqref{eq:reserve-overlap}. The reserve
types also generate this lattice, since reserve subsets attain $z_0$ and $z_0+u$ for
each $u\in U$.

Temporarily pack $\nu+1$ disjoint actual bases in the remainder using rank tests and
multiplicity counters. If this succeeds, restore these temporary counters and return
the two blocks as $B$ and the remaining labels as $M$. Any $\nu$ deletions miss a
basis. If the packing fails, move the completed bases, at most $r\nu$ labels,
permanently to $O$ and leave the independent part of an unfinished basis live. The
new remainder has rank below $r$, so \eqref{eq:reserve-overlap} forces
$|sU|<3M_0/4$. Move the two blocks to $O$. If no live label remains, return all
labels as outliers. Otherwise restart. In either kind of restart, the baseline
decreases by a factor at most $3/4$, also in original coordinates since all
character lifts preserve $s$-sumset cardinalities on every subset. Thus there are
$O(B_0)$ phases and \eqref{eq:block-length} proves \eqref{eq:reserve-budgets}.

\paragraph{Decoding in the input coordinates.}
Let $V$ be the final basis matrix in the retained rows and let
$\operatorname{pr}_e$ select the first $e$ rows. The decoder is
$F=V_*\pi^{-1}\operatorname{pr}_e V$. Indeed,
$\operatorname{pr}_e V u_i=\pi(V_*^{-1}v_i)$ for every lifted column.
Thus $\pi^{-1}$ recovers its normalized coordinates and multiplication
by $V_*$ restores the input column $v_i$. Since $F$ sends generators to
input vectors, its matrix in lattice bases is integral. If two lattice points in
$(q+1)\nu C$ have the same decoded image, their difference vanishes in the first $e$ rows.
Its coordinates in the final basis have magnitude at most $4(q+1)\nu\le8s$. Every
basis column's raw character coordinates have magnitude at most $\delta/(ts)$, so
each raw character coordinate of the difference has magnitude at most
$8r\delta/t<1$. If its preceding rows vanish, the next row is integral by the
character identity. Induction gives zero in all rows and proves injectivity on the
window. Since the window is symmetric and contains all lifted columns, equal and
opposite columns have the asserted consistent lifts.

\paragraph{Bit time and individual witnesses.}
Enumerate characters of $\Lambda/\mathbb Z^r$ in Smith coordinates \cite{kb}. Each
test scans the distinct working types. At most $q$ such character enumerations occur
per phase. In the final phase basis compute $sU$ by successive additions in
$\Lambda_0/(P_0\mathbb Z^r)$ with zero padding. Coordinate differences of two
$s$-sums have magnitude at most $4s<P_0$, so the group computation gives the exact
cardinality even after types have been removed. The baseline can first be computed
in these stabilized coordinates before any type is removed. Recompute only at a
change of support or a failed terminal packing, at most the number of types plus one
additional time per phase. Each computation uses $s$ layers with at most one scan
per type per layer. Its group order is bounded by \eqref{eq:local-index}.

During greedy additions maintain an ordered dictionary of distinct block sums and
their predecessors. Each is in $[-2n_{\mathrm{block}},2n_{\mathrm{block}}]^r$,
containing at most
$D_{\mathrm{cur}}(4n_{\mathrm{block}}+1)^r\le(qB_0)^{O(q)}G_{\mathrm{in}}$ lattice
points by \eqref{eq:local-index} and \eqref{eq:block-length}. Each maximizing type
is found by scanning the old support once per type, and that type's translate is
formed from the old dictionary. Rank packings take at most $\nu+1$ rounds. Both $s$
and $n_{\mathrm{block}}$ are linear in $\nu$ up to polynomial factors in $q,B_0$.
Guard computations are triggered by type exhaustion and are counted separately from
the additions, giving the single factor $1+\nu$ in \eqref{eq:reserve-time}.

Enumerating all $D_{\mathrm{cur}}$ representatives in $[0,1)^r$ modulo $\mathbb Z^r$
and adding the integer offsets in $[-R,R)^r$ enumerates $W$, of size
$D_{\mathrm{cur}}(2R)^r\le q^{O(q)}G_{\mathrm{in}}$. To find $x_i$, compute
$\mathbf{1}_{S_i}*\mathbf{1}_{-W}$ in $\Lambda_0/(M_1\mathbb Z^r)$ with
$M_1=8(n_{\max}+R+1)$, $n_{\max}$ the larger block length. Its period exceeds the
width of the bounding cube containing both the convolution support and $S_i$, so
evaluation on the latter gives the exact centre scores. The group has order
$V_1=D_{\mathrm{cur}}M_1^r\le(qB_0)^{O(q)}G_{\mathrm{in}}$. In Smith coordinates
with moduli $b_1,\ldots,b_k$, $k\le r$, encode an indicator at its mixed-radix
positions with radices $2b_j-1$. Coordinate sums have no carries and there are at
most $2^rV_1$ positions. Packing the indicators into integers with
$\lceil\log_2(V_1+1)\rceil$ bits per digit, exact multiplication \cite{hvh} gives
all unreduced coefficients without carries, each at most $V_1$. Reduce their
coordinates modulo $b_j$ and add. This costs
$2^{O(r)}V_1\operatorname{poly}(r,\log(2V_1))$ bit operations. For either requested
displacement $y$, scan $W$ for $w$ with $y-w\in W$, $x_1+w\in S_1$ and $x_2+y-w\in
S_2$. Such $w$ exists by filling. The two predecessor chains recover the actual
disjoint sets of labels.

A raw character row has a common denominator dividing the order of its group at
creation. Recompute each basis directly on actual columns in the stored raw rows, of
which there are fewer than $q$, and the original rows. Determinant bounds and
\eqref{eq:local-index} bound all resulting bit lengths by a polynomial in $q,B_0$
and the input bit length. In the final basis the block sums have denominator
dividing $D_{\mathrm{cur}}$ and magnitude at most $2n_{\mathrm{block}}$. Normal
forms, counters, ordered lookups and all address operations therefore have the same
polynomial bit overhead. Combining the phase, scan, and decoder counts gives
\eqref{eq:reserve-time}.
\end{proof}

\section{Constructing the weighted cover}\label{sec:cover}

At a fixed centre $t$ and gap $g$ abbreviate
$Q(t,g)=Q_{(t,f_{\pool}(t)+g)}$ and $S(t,g)=Q(t,g)\cap H_wP_{\pool}$.
The group condition of Lemma~\ref{lem:shared-thin} is sufficient for
correctness. To bound the work, we also control the number of parent
buffer points charged across groups.

\begin{lemma}[Weighted cover of a batch]\label{lem:cover}
Take interior positive-gap queries with targets in $\Lambda_{\pool}$, separating
those with $2KP_{\pool}\subseteq Q_q$ from those for which this containment fails.
For the scales in Section~\ref{sec:params} they can be assigned deterministically to
groups. Each group has a set of eligible queries containing its assigned sources, an
actual eligible anchor $v$ of maximum gap, a subspace $V$, and a computed
nonnegative integer $c_v$. For each eligible $q$,
\[
 g_q\le g_v,\quad t_q-t_v\in3\alpha S_v,\quad Q_q\subseteq 2Q_v,\quad
 S_v\cap V\subseteq C(D+1)(S_q\cap V).
\]
All columns $a$ with $g_0a\in Q_v$ lie in $V$. Within this group $c_v$ bounds the
number of distinct parent-lattice points charged with margin to any of its eligible
sources. Across both families, including repeated uses of an actual anchor,
\[
 \sum_v c_v\le A_{\mathrm{cov}} w,\qquad
 A_{\mathrm{cov}}=C(1+D\log(D+2))(D+1)^2\,[1+F_0+D\log(2+(D+1)H_w)]
\]

for an absolute $C$. With $Y=2+D+\lceil\log_2\Delta\rceil$ the
construction uses $Y^{O(D)}(1+w)I^{O(1)}$ bit operations,
with absolute constants.
\end{lemma}

\begin{proof}
Temporarily identify each source $q$ with its weight $t_q$ when adding a
displacement. Write $\varepsilon=\varepsilon_i$, $H_b=H_{b,i}$, $P=P_{\pool}$,
$\Lambda=\Lambda_{\pool}$. There are at most $w$ distinct filtered targets. Store
the source list in dictionaries keyed by lattice point and class. Every LP below
concerns one source or a constant number of bodies. All scale reciprocals used to
form grids and all logarithmic size bounds in this construction are $Y^{O(1)}$ by
\eqref{eq:window}.

\paragraph{Section comparisons.} Fix a centre $t$ and gap $g$. If $u\in\xi S(t,g)$,
$0<\xi<1/2$, lift $u$ to $(u,b)$ in the $\xi$-scaled epigraph Macbeath body at
$(t,f(t)+g)$. Convex interpolation on the two segments to $t\pm u/\xi$ gives
$|f(t+u)-f(t)-b|\le\xi g$. The vertical segment of radius $g$ belongs to the
Macbeath body, so $(u,f(t+u)-f(t))$ lies in its $2\xi$-dilate. Applying the Macbeath
comparison \cite[Lemma~6.1]{cmzo}, projecting, and intersecting with $H_wP$ yields
\begin{equation}
 (1-2\xi)S(t,g)\subseteq S(t+u,g)\subseteq(1+2\xi)S(t,g). \label{eq:cover-comparison}
\end{equation}
The same comparison holds for $Q$. At any fixed centre both families are nested in the gap.
Take $h_i=h(1+50\alpha)^i$, $0\le i\le2D+2$. Among the odd $j\in[1,2D+1]$ there is
one for which the spans of the lattice points in $h_{j-1}S_q$ and $h_{j+1}S_q$
agree, since the ranks can increase at most $D$ times. Denote the common subspace by
$V$. If $z-q\in4\alpha S_q$, sandwiching at scale $h_j$ in
\eqref{eq:cover-comparison} gives
\begin{equation}
  V=\operatorname{span}(h_j S(z,g_q)\cap\Lambda).                \label{eq:stable-span}
\end{equation}
In particular $q+4\varepsilon S_q$ meets the lattice only in $q+V$, and $g_0a_i\in
S_q$ implies $a_i\in V$ by $h g_0\ge1$. In each positive-dimensional section the
lattice $\Lambda\cap V$ has a fundamental region inside $(\dim V)h_j(S_q\cap V)$ by
rounding in a spanning lattice tuple. Thus its lattice count and its intrinsic
volume divided by lattice covolume differ by factors bounded by $(1\pm e h_j)^e$,
$e=\dim V$. Here $h_j\le3h$ and $e^2 h_j<1/100$. At a common centre, if symmetric
bodies $K_1\subseteq K_2$ in $e$ dimensions have volume ratio
$R=\vol(K_2)/\vol(K_1)$, then $K_2\subseteq eR K_1$. Indeed the central section
orthogonal to a separating normal has maximal area by Brunn concavity. Joining it to
opposite points of $K_2$ at $t$ times the support of $K_1$ gives volume at least
$(t/e)\vol(K_1)$. Together with \eqref{eq:cover-comparison}, this gives the
comparison of eligible sources in their common subspace. If a candidate $v$ covers
$q$ at radius $a=(1+1/(8D))\alpha$ and has maximum eligible gap $g_*$, these
inclusions give
\begin{equation}
    q+(4\varepsilon S_q\cap V)
      \ \subseteq\ v+(1+1/D)\alpha(S(v,g_*)\cap V).             \label{eq:proxy-window}
\end{equation}
Indeed $a+4\varepsilon\le (1-2a)(1+1/D)\alpha$ by the choices of $\alpha,\omega$.
Thus the right side is a single lattice window sufficient for all eligible charges.
\paragraph{Lattice and volume probes.} We use the deterministic fixed-dimensional
integer feasibility algorithm of Kannan \cite[p.~434]{kannanIP}. For a bounded
well-described rational polytope in $e$ lattice coordinates, with exact separation,
the bit time is $(e+2)^{O(e)}$ times an absolute polynomial in the description and
separation cost. For a rational affine section, determine its affine hull by exact
linear optimization, test its intersection with the lattice by a normal form, and
use coordinates of the resulting lattice coset. The projected polytopes used here
have polynomial-bit supporting descriptions. In the marginal-list formulation of
Lemma~\ref{lem:lists} the number of continuous variables and the facet bit lengths
are polynomial. Projection preserves a polynomial facet-bit bound by
subdeterminants, and optimizing on the projection amounts to optimizing in the
extension. Strong separation follows from the rational separation--optimization
equivalence \cite[Theorem~6.4.9]{gls}. A lattice window is enumerated by bisecting
bounded integral coordinate intervals and discarding empty subboxes with this
feasibility test. The depth is polynomial in the bit lengths and there are at most
that many nonempty boxes per output point, plus their empty siblings. Thus the
enumeration has the same dimension factor per output (and one initial test).
To find a span $\operatorname{span}(h_jS_q\cap\Lambda)$, maintain
independent lattice vectors already found. In lattice coordinates
take integral normals spanning their orthogonal complement. Search
for one point in $h_jS_q$ pairing to at least one with a normal or
its negative. A success increases rank, and failure of all such tests
certifies the span. There are $O(D^2)$ tests per scale. The vectors,
bases and normals have polynomial bit length since the search windows
are bounded and the permanent coordinates are reset.

For any full-dimensional rationally described symmetric body $C$ in
an $e$-space, approximate its intrinsic volume deterministically with
$(e+2)^{O(e)}$ LP operations. Choose a rational barycentric spanner,
so in its coordinates the unit $\ell_1$ ball is in $C$ and
$C\subseteq[-2,2]^e$. On a grid of spacing $1/(100(e+1)^2)$ count
centres in $C$. Its marked cubes, including their boundaries, contain
$(1-1/(100(e+1)))C$ and lie in $(1+1/(100(e+1)))C$. Taking inverse
coordinate changes and the known lattice covolume gives the normalized
volume to within $2^{1/20}$ because the determining factor is bounded by
$(1\pm e/(200(e+1)^2))^e$ when half the cell side is used.
The spanner uses successive determinant-doubling LP replacements,
with polynomially many basic optimizers of controlled bit length.
Group by dyadic bins of the resulting intrinsic estimates for
$S_q\cap V$, in addition to the stable scale, the span $V$, and its
source plane $q+V$. Within a class the true
intrinsic volumes are comparable within a factor three.
In a fixed span and coset, the number of bins is $O(1+F_0+D\log(2+(D+1)H_w))$. For
the lower bound on $\vol_V(S_q\cap V)/\det(\Lambda\cap V)$ use the
fundamental-region estimate following \eqref{eq:stable-span} and the presence of
zero. For the upper bound, join $P\cap V$ to complementary actual parent columns by
successive symmetric double cones. This gives $e!\vol_V(P\cap
V)/(2^e\det(\Lambda\cap V))\le\Psi(\pool)$ by the integer index of the resulting
lattice, and $S_q\subseteq H_wP$. At $e=0$ use counting measure. A common class
means the same stable index $j$, the same $V$ and plane, and the same bin, as well
as the same deep/thin classification.
\paragraph{Sparse incidences.}
Within one class write $C_q=S_q\cap V$ and
$\beta=\alpha/(1000(D+1))$. Process targets in nondecreasing gap
order. Retain the first unassigned $u$ as a representative and assign
every remaining $q$ whose $q+\beta C_q$ has interior intersection with
$u+\beta C_u$, using relative interiors in the common plane.
At this intersection fixed-gap centre comparison \eqref{eq:cover-comparison} and gap nesting
give $C_u\subseteq(1+2\beta)(1-2\beta)^{-1} C_q$.
Comparability of class volumes and the symmetric double-cone bound
give the reverse inclusion $C_q\subseteq c(D+1)C_u$, with an
absolute $c$. Hence every such $q$ lies in $u+c'(D+1)\beta C_u$.
Enumerate the lattice points there in the class plane, look them up
in the class dictionary and test interior intersection by LP.
Use any fixed order for equal gaps. The retained $\beta$-boxes have
disjoint interiors and every associated $q$ satisfies
$u-q\in(2+O(\beta))\beta C_q$. A zero-dimensional class contains a single target.

In a barycentric spanner of $C_u$, a grid of spacing $\alpha/(c_0(D+1)^3)$ covers
$B_u=u+\alpha C_u$ with errors in $\alpha C_u/(c_1(D+1)^2)$ for sufficiently large
absolute constants $c_1\ge10^4$ and $c_0\ge2c_1$. Retain the grid points in the box
enlarged by that error. The bounding cube of the spanner contains $(D+2)^{O(D)}$
grid points. The rank-zero net is a singleton.

A proxy $v$
produced by $u$ covers a representative $t$ if $v-t\in a_0 C_t$
where $a_0=(1+1/(20D))\alpha$. Its full eligible set consists of
all original class members with $v-q\in a C_q$,
$a=(1+1/(8D))\alpha$. Covering $t$ makes each original assigned to
$t$ eligible by the preceding one-sided comparison. At $v$ all eligible
sections compare in both directions within $c(D+1)$. To see this, transport to
$v$ by \eqref{eq:cover-comparison}, use nesting there, the class volume bin and the
double-cone estimate, then transport back. The producer's net is
within $(1+1/(100D))\alpha C_u$ of $u$, so $u$ is eligible.
Consequently all eligible sources lie in $u+c'(D+1)\alpha C_u$.
Enumerate this window at the producer, including sites already covered
in the representative construction, and use LP tests for each proxy.
Keep the maximum-gap original source among all eligible ones.

All incidence generation just described is linear in $w$ up to the
stated factor. Indeed put
$\delta=\min(\beta/2,\varepsilon/2,H_b/(2H_w))$.
The inner representative windows $u+\delta C_u$ lie in their actual
parent buffers and are disjoint within their class. At a fixed parent
lattice point $p$ there are only
$O((D+1)^2(1+F_0+D\log(2+(D+1)H_w)))$ possible classes meeting
these inner windows. Indeed, the stable span at $p$ is among the nested
lattice spans at its fixed class scale, the plane is $p+V$, and
there are only the indicated number of scales and volume bins.
This follows from \eqref{eq:stable-span}, with $p-u\in\delta S_u$.
For each representative use lattice folding in $\Lambda\cap V$:
the number of points of $u+t C_u$ is at most
$\lceil 2t/\delta+1\rceil^{\dim V}$ times the count in
$u+\delta C_u$, by taking differences within each residue class
modulo the indicated integer. This holds since $u$ is integral.
Taking $t=c'(D+1)\alpha$ or increasing that absolute constant
therefore bounds the sum of all producer-envelope listings.
Multiplication by the net size still costs $Y^{O(D)}w$ elementary operations.
Empty tests are paid by the representative itself.

\paragraph{Deterministic proxy weights.}
For one proxy with producer $u$, cover a parallelepiped containing
$u+c''(D+1)\alpha C_u$ with rational half-open grid cells in a
barycentric spanner of $C_u$. Give the cells side at most
$\lambda/(100(c+1)(D+1)^2)$ in those coordinates. Their closures
have difference body in $\lambda C_q$ for every eligible $q$,
using the two-sided section comparison with $C_u$ and
$[-1,1]^e\subseteq e C_u$ in spanner coordinates. Include all
cells meeting the bounded parallelepiped. There are
$(1+(D+2)^{O(1)}/\lambda)^{O(D)}$ cells per proxy. For each
eligible $q$ mark a cell if all vertices of its closure are in
$q+(\varepsilon Q_q\cap H_bP)$, by exact LP tests. Retain the union
of these marks as a bit array. A marked site in the parent lattice
is a true parent-buffer point by convexity. Conversely any charge
from an eligible source satisfying \eqref{eq:margin} has its cell marked:
every displacement inside the closure is in
$\lambda C_q\subseteq\lambda Q_q\cap\lambda H_wP$.
The charged point is in the common plane by the stable-span property.

Let $g_*$ be the largest eligible gap. As proxy cost take the number
of lattice points of the common plane in
$v+(1+1/D)\alpha(S(v,g_*)\cap V)$ whose cells are marked.
Here $S(v,g)=Q(v,g)\cap H_wP$. This window lies inside the enlarged
producer envelope above by \eqref{eq:cover-comparison} and intrinsic comparability, and all
charges from eligible sources are in it by \eqref{eq:proxy-window}. Scan the precomputed
producer list, test the window by LP, and consult the cell array.
This proxy cost pays every charge required of it, and is bounded above
by the cost computed using the exact union of all parent buffers.
In particular there is no need to test a lattice site against an
unbounded number of sources from overlapping windows. Marking every
cell for every eligible source multiplies the preceding sparse
incidence bound only by $Y^{O(D)}$.

\paragraph{Bounding the total cost.}
We use a fractional cover only for the analysis. In a class of dimension
$e>0$, put density $\max_{u:z\in B_u}1/\vol_V(B_u)$ on the union of
the representative boxes $B_u=u+\alpha C_u$. Each box receives mass
at least one. Map each $z$ to a nearest grid point $v$ of a containing
box $B_u$ in its spanner coordinates, breaking ties by fixed orders.
This measurable map satisfies
\[
 v-z\in\frac{\alpha}{c_1(D+1)^2}C_u.
\]
If $z\in B_t$ also, transport both sections to $z$ by
\eqref{eq:cover-comparison}. Nesting and the volume bin give
$C_u\subseteq c(D+1)C_t$. Choosing $c_1$ large enough makes
$v-t\in a_0 C_t$. Thus the mass assigned to each proxy gives a
fractional cover of the representatives.

Fix a parent-buffer point $p$ counted by this proxy and let $t$ be its
maximum-gap eligible source. Write $C(v,g)=S(v,g)\cap V$.
The window definition gives $p-v\in(1+1/D)\alpha C(v,g_t)$.
Since $v-t\in aC_t$, comparison at $t$ gives $p-t\in4\alpha C_t$.
Also $u$ is eligible, whence $C_u\subseteq c(D+1)C_t$. Combining
the grid error with the window radius and transporting the bodies
to $p$ yields
\[
 z-p\in\bigl(1+O(1/D)\bigr)\alpha C(p,g_t).
\]
Indeed $C(v,g_t)\subseteq(1+2a)C_t$ and
$(1-8\alpha)C_t\subseteq C(p,g_t)$. At $p$ these sections are
nested as $g_t$ varies. The largest has volume at most a constant
times the smallest representative section volume in the class, by
the common bin and $(1+8\alpha)^e=O(1)$. The extra dilation also
has volume factor $O(1)$ since $e\le D$. Multiplying this volume
bound, including the factor $\alpha^e$, by the maximum density
shows that $p$ incurs fractional cost $O(1)$ in the class.
For $e=0$ use counting measure. The number of participating classes
at $p$ is bounded as before, using~\eqref{eq:stable-span} at their
maximum-gap sources. Summing over the $w$ parent-buffer points
bounds the fractional cost.

A proxy covers at most $(c'(D+1))^{O(D)}$ representatives. Indeed
their disjoint open $\beta$-boxes lie in a translate of
$O(D+1)\alpha C_u$, and their section volumes are comparable.
The weighted greedy algorithm~\cite{chvatal} loses at most the harmonic
number of this maximum cardinality. To see the comparison with the
fractional cost, charge each newly covered representative the price
per new representative in the chosen set. Whenever a proxy of cost
$c'$ has $k$ representatives left, the next price is at most $c'/k$.
The sum of charges on a set of size $l$ is thus at most
$c'\sum_{k=1}^l 1/k$. Multiply by the fractional weights and sum.
The loss is $O(1+D\log(D+2))$, as required in the definition of $A_{\mathrm{cov}}$.

Implement the greedy algorithm
with covered-representative flags, reverse incidence lists and a heap
of cost per uncovered representative, taking free sets first. Each
incidence changes at most once and heap comparisons use integer
cross products. Assign every covered representative's originals to
one selected proxy and include each selected proxy's actual working
anchor as needed. This proves the claimed total-charge and local-work
bounds, including all deterministic selection and incidence operations.
For each selected proxy, comparisons \eqref{eq:cover-comparison} at the proxy and
gap nesting give $S_q\subseteq (1+2a)(1-2a)^{-1}S_t$ for its actual maximum-gap
source $t$, and the same holds for $Q$. The triangle inequality gives
$t_q-t_t\in3\alpha S_t$ at these scales. The reverse comparison on $V$ follows at
the common centre from nesting and the common volume bin, then by
\eqref{eq:cover-comparison} at both sources. These prove all the asserted anchor
relations.
\end{proof}

\section{Choosing the thin transfer by section volumes}\label{sec:thin-scale}

A thin transfer is exact at every scale in Lemma~\ref{lem:single-thin}.
We now select a scale at which the number of child buffer points can be
charged to a small power of the lost volume, even if the surviving
columns lose rank.

\begin{lemma}[Choosing a thin transfer scale]\label{lem:thin}
At a thin group of rank $r$ consider increasing scales $g_j=g_0 B^j$, and retain all
labels in $U_j=\{i:g_j a_i\in Q_v\}$. There is a computable $j\ge1$ for which
transferring the complement of $\pool'=U_{j-1}$ by a single table preserves every
possible strict completion up to allowance dominance. For $b=1/(4k)$, with $k$ from
Section~\ref{sec:params}, the child mass satisfies
\[
 w'\le C_{\mathrm{thin}}c_v B^{b(r-\rank \pool')}(\Psi(\pool)/\Psi(\pool'))^b .
\]
For $\rank \pool'=r$ one also has $\Psi(\pool)/\Psi(\pool')\ge g_0/(2rK)$.
\end{lemma}

\begin{proof}
Let $b=1/(4k)$ with the global choice of $k$, and write $Q=Q_v$, $r=\rank \pool$,
$P=P_{\pool}$, $S_v=Q\cap H_wP$ and $\rho=\rho_s$. If $L_V=C(D+1)$ is the
reverse-comparison factor of Lemma~\ref{lem:cover}, then $\rho L_V\le\lambda$. The
scales of Section~\ref{sec:params} give $g_s\le H_w/r$, $\rho g_0\ge 100(D+1)^2$,
and the span of $U_0$ is in the cover subspace $V$.

Define $C_j=P\cap (Q/g_j)$,
$U_j=\{i:a_i\in C_j\}$, $W_j=\operatorname{span} U_j$,
$e_j=\dim W_j$, $\Lambda_j=\operatorname{lat}(U_j)$.
Write $p_j=\Psi(U_j)$ and let
\[
 V_j=\frac{e_j!\operatorname{vol}_{W_j}(C_j\cap W_j)}
                {2^{e_j}\det\Lambda_j}
\]
be the normalized volume of the continuous section. Define
\[
 b_j=\log_2\frac{\Psi(\pool)}{V_j}+(r-e_j)\log_2 B,\qquad
 u_j=\log_2\frac{\Psi(\pool)}{p_j}+(r-e_j)\log_2 B .
\]
At zero rank set both normalized volumes equal to one. The
inclusion $P_{U_j}\subseteq C_j\cap W_j$ gives $p_j\le V_j$.
Joining the section to complementary actual parent columns gives
$V_j\le\Psi(\pool)$, since the lattice generated by $\Lambda_j$ and
those columns is a sublattice of the parent lattice of integer
index at least one. Thus $0\le b_j\le u_j\le F_0+r\log_2 B$.

\paragraph{Incremental volume bound.}
Use unprimed radii $\varepsilon,H_b$ at the parent and primed radii
$\varepsilon',H_b'$ at the child. Consider transferring
$E=\pool\setminus U_{j-1}$, $1\le j\le s$,
and set $W=W_{j-1}$, $e=e_{j-1}$, $d=e-e_j$. Filter and merge
the exact strict-threshold table. For each distinct point $y$ in the
union of the child buffers, choose one retained residual whose buffer
contains $y$ and fix one attaining predecessor $(q,Y)$ for that residual.
Here $q$ is the source and $Y$ is the endpoint assignment on $E$.
Thus $y=t_q-A_EY+z$ with $z\in\varepsilon' Q_q\cap H_b'P_{U_{j-1}}$.
Spread one unit of mass from $y$ uniformly over
\[
 p=y+A_EY+a,\qquad
 a\in S\cap\Lambda_{j-1},\qquad S=\rho(S_v\cap W).
\]
By the section comparison and the decreases of the two radii, each $p$
is a parent buffer point with $p-t_q\in V\cap\varepsilon S_q$, since
$H_b\le\varepsilon H_w$. For fixed $y$ and $p$ the shift $a=p-y-A_EY$
is unique. Thus $y$ contributes at most $1/|S\cap\Lambda_{j-1}|$ to $p$,
even if several child buffers contain $y$.

Fix $p,v$ and one contributing assignment $Y^0$. The one-sided
deviation bound applies to each contributing $Y$ after extending it
by an affordable fractional assignment at its own source. Relative
to the common anchor fractional optimum $x^0$ it gives
$\sum_{i\in E}|Y_i-x_i^0|[-a_i,a_i]\subseteq 3Q$ and
$\sum_{i\in E}|Y_i-x_i^0|\,\|a_i\|_Q\le3r$. For $Y,Y^0$,
the first inclusion gives $A_E(Y-Y^0)\in6Q$ and the second gives
$\sum_{i\in E}|Y_i-Y_i^0|\le6r g_{j-1}$, because each
transferred column has gauge greater than $1/g_{j-1}$. Also
$A_E(Y-Y^0)\in W$ by the fixed image point. Together these give
\[
           A_E(Y-Y^0)\in6r g_{j-1}(C_{j-1}\cap W).
\]
This intersection keeps the cost constraint on the differences as
well as the bound on their lengths.

For $e>0$ take a maximal packing with these differences as centres
by disjoint interiors of translates of
$(\rho g_j/(2r))(C_j\cap W)$. Its cardinality is bounded by
\[
  \left(1+\frac{12r^2}{\rho B}\right)^e
  \frac{\operatorname{vol}_{W}(C_{j-1}\cap W)}
       {\operatorname{vol}_{W}(C_j\cap W)}
  \ \le\ 2
  \frac{\operatorname{vol}_{W}(C_{j-1}\cap W)}
       {\operatorname{vol}_{W}(C_j\cap W)} .
\]
Indeed $C_j\subseteq C_{j-1}$ and $g_jC_j\subseteq S_v$.
Maximality places every difference within $S/r$ of some centre.
The points $y$ in one cluster therefore lie in a translate $t+(1+1/r)S$.

To bound the mass from this cluster, put $\tau=e/(\rho g_{j-1})$.
Since $S$ contains $\rho g_{j-1}P_{U_{j-1}}$, the centred half-open
parallelepiped of any $e$ independent columns of $U_{j-1}$ lies in
$\tau S$. These columns generate a sublattice of $\Lambda_{j-1}$, so
each coset in $W/\Lambda_{j-1}$ meets the parallelepiped in a nonempty
finite set. Taking the lexicographically first point of each such set
gives a fundamental domain $\mathcal F$. The cells $x+\mathcal F$
with $x\in S\cap\Lambda_{j-1}$ cover $(1-\tau)S$, since subtracting
any element of $\mathcal F$ from a point of $(1-\tau)S$ stays in $S$.
The cells with centres in $t+(1+1/r)S$ lie in $t+(1+1/r+\tau)S$.
Comparing volumes of these disjoint cells bounds the charge at $p$
from one cluster by
\[
 \frac{|(t+(1+1/r)S)\cap\Lambda_{j-1}|}{|S\cap\Lambda_{j-1}|}
 \le \left(\frac{1+1/r+\tau}{1-\tau}\right)^e=O(1),
\]
since $e\le r$ and $e\tau\le D^2/(\rho g_0)\le1/100$.
At $e=0$ the single child point contributes at most one.

Choose $d$ actual columns $c_1,\ldots,c_d$ of $U_{j-1}$ completing
$W_j$ to $W$. Their scaled versions $c_i/B$ belong to $C_j$.
The symmetric join of $C_j\cap W_j$ with the pairs $\pm c_i/B$
lies in $C_j\cap W$. In the normalization of $W,\Lambda_{j-1}$
its volume is
\[
        B^{-d}V_j
       [\Lambda_{j-1}:\Lambda_j+\textstyle\sum_i\mathbb Z c_i].
\]
This follows by integrating successive symmetric double cones, and
holds also for $e_j=0$. Consequently the section-volume ratio above
is at most $B^d V_{j-1}/V_j=2^{b_j-b_{j-1}}$. The ratio is at
least one, so $b_j$ is nondecreasing. At each point the charge
density is at most an absolute constant times
$2^{b_j-b_{j-1}}$, including across changes of rank.

\paragraph{Selecting a level.}
Take
\[
       s=2+\left\lceil
       \frac{\log(2+F_0+D\log_2 B)}{\log(1+b)}
       \right\rceil .
\]
For some $1\le j\le s$,
$b_j-b_{j-1}\le b\,u_{j-1}+1$. Otherwise
$b_j>(1+b)b_{j-1}+1$ at every step, exceeding the upper bound
on $b_s$. The data are computable to absolute additive error
$1/10$ in logarithmic scale. For a section or polytope in its
own rank $e>0$, find a rational actual or LP barycentric spanner
which places the body between $[-1/e,1/e]^e$ and $[-2,2]^e$.
In these coordinates enumerate mesh points with spacing
$1/(1000(D+1)^2)$, testing membership by rational LP. The union
of the corresponding cubes around accepted points lies between
the body scaled by $1\pm e/(2000(D+1)^2)$, since each grid cell
centred at zero is contained in this fraction of the body.
Multiplying the count by the mesh-cell volume and the coordinate
Jacobian therefore approximates volume within $2^{1/20}$.
Use independent rational coordinates in the span, obtain the
lattice determinant there by integer normal form, and take ratios
in that same measure. This costs $(D+1)^{O(D)}$ times an
absolute-degree polynomial in the encoding, without a factor for
the number of lattice points. The rank-zero values are exact.
Allowing a constant slack when selecting the first valid comparison
of the estimates returns $b_j-b_{j-1}\le b\,u_{j-1}+O(1)$.
For $b=1/(4k)$, rational estimates may be compared by raising to
integer powers. Accordingly the per-anchor density is bounded by
\[
       O(1)\left(\frac{\Psi(\pool)}{\Psi(U_{j-1})}\right)^{b}
                  B^{(r-e_{j-1})b}.
\]

Thinness at the actual anchor supplies a functional $f$ with
$h_Q(f)<2Kh_P(f)$. If $U_0$ has full rank, $P_{U_0}$ lies in the
central slab of $P$ of relative width at most $2K/g_0$. The two cones joining any
parallel cross section to extreme points on the two supporting planes give an upper
bound $r\vol(P)$ divided by the full width for the section area. Integrating across
this slab bounds its volume by $(2rK/g_0)\operatorname{vol}P$,
and the sublattice covolume cannot decrease. Hence every equal-rank
choice of $U_{j-1}$ has
$\Psi(\pool)/\Psi(U_{j-1})\ge g_0/(2rK)$.
The margin in \eqref{eq:margin} also holds for every point used in the spread
because the child displacement uses the child widths, and the additional shift uses
at most $\lambda S_q$ while the two parent widths increase by $4\lambda$ and
$2\lambda H_w$. Each density bound above therefore applies on at most $c_v$ points
of the parent. This proves the claimed total per-group charge, including a change of
rank.
\end{proof}

\section{Running time}\label{sec:time}
\subsection{Implicit costs and local computation}\label{sec:lists}
A binary capacity can represent far more labels than the running time
permits us to write down. We first show how to implement fractional
optimization and table transfers directly on marginal lists. Let
$P_{\mathrm{lab}}=\sum_i U_i$ be the total number of conceptual labels and
$N$ the number of input lists.

\begin{lemma}[One column per surviving list]\label{lem:lists}
At every stored node the surviving labels of one original list have the same current
weight. Every LP used for one query, one anchor or one lattice window can be solved
with an absolute polynomial number of bit operations in $I$ and the temporary
coefficient bit lengths. The number of surviving labels enters this polynomial
through $\log(P_{\mathrm{lab}}+2)$.
\end{lemma}
\begin{proof}
Initially every label in a marginal list has its variable's column. A
restriction or change of basis preserves equality. In a lift,
Theorem~\ref{th:reserve} maps equal signed columns
to equal columns and opposite signed columns to opposite columns.
Undoing the working signs gives one permanent column for all surviving
labels of the list.

Store each original list as a persistent balanced tree of surviving original-index
intervals, ordered by (cost, label), with counts and original cost sums at each
node. Initially a nonempty list has a single leaf. To split at a surviving rank,
descend by counts and, if the cut lies inside a leaf, obtain the two interval sums
from the endpoint formula in Section~\ref{sec:window}. A rank cut, prefix-sum query,
or join of consecutive pieces takes $O(\log(U_i+2))$ tree operations on list $i$.
Extracting or deleting a rank interval uses two cuts, and deleting a singleton is
the same operation. Copy the affected paths and share untouched subtrees. The
complements and unions used here join ordered pieces from a constant number of cuts,
apart from separately charged singleton changes. A full-lattice restriction keeps or
omits each entire surviving list. Counts require $O(\log(P_{\mathrm{lab}}+2))$ bits
and cost sums require only the marginal bit bound plus this many bits.

For one list of $p$ labels with costs $d_1\le\cdots\le d_p$, the projection onto
fractional count $z$ and total cost $v$ is given by
\[
          0\le z\le p,\qquad H_-(z)\le v\le H_+(z).
\]
Here $H_-$ interpolates the prefix sums and $H_+$ the suffix sums, both starting at
zero. At fixed $z$, exchanging mass proves the extreme values, and convexity gives
the whole interval between them. A violated supporting inequality on either side is
obtained from two rank queries and a prefix sum. Thus one needs only two continuous
variables per list and an exact separation oracle with rational rows of bounded bit
length. For linear costs all these inequalities collapse to an equality. Temporary
costs on a list of one working orientation are affine functions of its original
cost. The sign and comparisons with two thresholds split it into a bounded number of
intervals. Such intervals admit the same projection. This covers weight, reduced
cost, fibre, and projected-epigraph constraints, including a constant number of
copies of the box. A homogenized copy at scale $\lambda\ge0$ uses the inequalities
$v\ge az+\lambda b$ or $v\le az+\lambda b$ obtained from a supporting line $az+b$.
First test $\lambda\ge0$, $0\le z\le p\lambda$, and $-pM\lambda\le v\le pM\lambda$,
where $M=\max_j|d_j|$ for this list (zero for the empty list). These inequalities
are valid at every scale and any violated one separates globally. At $\lambda=0$
they force $z=v=0$. At $\lambda>0$ test $(z/\lambda,v/\lambda)$ in the original
projection and homogenize any violated supporting inequality. Slopes are list
entries and intercepts are differences of prefix or suffix sums and rank times
slope, so each separating row has polynomial encoding length.

The equivalence of separation and optimization for well-described rational
polyhedra~\cite{gls} now gives primal optima and, where needed, optimal
multipliers. Explicitly, a dual
for minimizing a linear objective on box assignments with a fixed number of weight
and cost rows has a concave term equal to the sum of the smaller of zero and an
affine reduced coefficient on each label. Each list contributes an interval sum.
Its active endpoints give a supporting row, hence an exact separation oracle
for the hypograph. This computes the supporting price and the cost multiplier in
Lemma~\ref{lem:deep-reduction} with the same bit bounds. Normalization by one price
and selecting the $\nu$ largest absolute affine values per anchor are done by rank
cuts and ordered end extractions, with at most $O(N+\nu)$ selections apart from a
polynomial in $I$.

For a thin anchor, realize the optimal fractional counts by cheapest prefixes in
each list. Rounding the possible fractional last copy to its nearest endpoint leaves
a prefix and a suffix, determined by one rank cut. Testing whether a whole column is
forced at a boundary target uses the minimum and maximum aggregate count. In a
fractional box all labels of that column can be permuted, so a forced lower or upper
endpoint fixes the entire column group. Grouping equal exposed faces is therefore
polynomial per query.
\end{proof}

\begin{lemma}[Coordinate reset]\label{lem:reset}
Let $a_1,\ldots,a_p$ be rational generators spanning a $d$-space, let
$\Lambda=\operatorname{lat}(a_i)$ and let $\Psi$ denote their normalized
symmetric-hull volume. An invertible rational change of coordinates in their span
makes all generators integral and bounded by $\Psi$ in the infinity norm. With
generators specified by their distinct vectors, the change and the new generated
lattice can be computed in time polynomial in their bit description. The lattice in
the resulting ambient integer coordinates is retained explicitly.
\end{lemma}
\begin{proof}
In positive rank choose independent coordinate rows and any actual column basis $B$.
Compute $t=[\Lambda:B\Z^d]=|\det B|/\operatorname{covol}(\Lambda)$ by Hermite normal
form \cite{kb}. If $B_{j\leftarrow a}$ replaces column $j$ by a generator $a$,
Cramer's rule gives
\[
 \bigl|(tB^{-1}a)_j\bigr|
   =\frac{|\det B_{j\leftarrow a}|}{\operatorname{covol}(\Lambda)}.
\]
When the numerator is nonzero, the ratio is the index of another actual column
basis, an integer at most $\Psi$ by Lemma~\ref{lem:normalized-volume}. Thus the
matrix $tB^{-1}$ gives the claimed bounds. Apply it also to the targets and compute
the transformed generated lattice by normal form. All these operations have
polynomial bit cost. Rank zero is immediate.
\end{proof}

After a lift apply this reset immediately. At other nodes retain the current
coordinates, projecting onto independent rows after a rank loss and testing
membership in the corresponding span. Each stored column therefore has entries
bounded by $\max(\Psi_0,\Delta)$. Surviving targets are in the zonotope of at most
$\sum_i(u_i-\ell_i)$ binary-encoded labels, so their bit lengths and the lengths of
table addresses are polynomial in $I$ and in the parameter bit lengths. Each
allowance subtracts costs of disjoint original labels from the root threshold.
Normal forms, spanner optimizers and LP duals use fresh bounded-bit descriptions at
the next node. Store the witness maps separately. With the choices in
Section~\ref{sec:params} these polynomial costs have absolute degree, and polynomial
factors in the dimension parameters fit in $Y^{O(D)}$.

\paragraph{Processing a selected group.}
We detail the grouped update of~\cite[Lemmas~11.1--11.2]{cmzo} to
make the dimension dependence explicit. For $p$ labels with the same
oriented flip column $a$, let $C(l)$ be the sum of the $l$ least
flip costs for $0\le l\le p$. This discrete convex function is
available by rank. When $a=0$, take all improving flips locally.

For $a\ne0$, partition the sites into cosets of $\Z a$ in $\Lambda_{\pool}$,
using normal forms. Even on one line there may be several cosets,
as with even and odd sites for $a=2$ in $\Z$. Use a coordinate that
increases by one per flip. Within each coset the sites form an integer
interval by convexity of the clipping window. If $F(j)$ is the negative
of the best incoming allowance at site $j$, the updated value at $i$ is
\[
        \min_{j:\,0\le i-j\le p}\bigl(F(j)+C(i-j)\bigr).
\]
Discard unreachable input sites and skip rows with no feasible
predecessor. The leftmost minimizing index is nondecreasing. In fact,
if $i<i'$ were assigned $j'>j$ and $j$, respectively, then both
uncrossed pairs would be feasible and convexity gives
\[
 C(i-j)+C(i'-j')\le C(i-j')+C(i'-j).
\]
This contradicts optimality or the leftmost tie rule. Compute the
middle row by scanning its candidate range, then use its minimizer to
split the ranges for the rows on either side. Each recursion level
scans a linear number of entries, counting shared endpoints.
For $M$ window sites this takes $O(M\log(2M))$ evaluations in total,
including predecessor recovery. Every intermediate flip stays between
its two endpoints and hence inside the window.

A thin transfer uses at most two endpoint portions per surviving marginal list. At a
fixed threshold the canonical core contains every threshold label in its generated
lattice, since adding such a label preserves resilience. Thus the price sign, the
cheapness cut and the lattice restriction select a bounded number of intervals per
input list. The outliers, reserve and dual exceptions contribute $O(k_0)$ further
singletons. List cuts and deletions have the cost stated above. Treating portions of
different lists consecutively is sufficient. Positivity, lattice and zonotope
filters are input-polynomial per entry. Hermite forms of full restoration lattices
give identical-pool keys within a segment layer. Sorting the emitted records and
tracing predecessors cost a logarithmic factor in the number of records and a
polynomial in their bit lengths.

\begin{proposition}[Work at one node]\label{prop:local}
A node of nonzero mass $w$ takes at most $Y^{O(D)}(1+\nu)^2wI^{O(1)}$ bit
operations, including construction of its children.
\end{proposition}
\begin{proof}
The cover costs $Y^{O(D)}(1+w)I^{O(1)}$ by
Lemma~\ref{lem:cover}. To see the absolute dimension dependence,
the number of stable scales and volume bins is bounded by an absolute
power of $Y$. The net, lattice folding, cell enumeration and
fixed-dimensional probes in the construction each use
$(1+(D+2)^{O(1)}/\lambda)^{O(D)}\le Y^{O(D)}$ operations per
charged site, including the enumeration of incidences. For each selected group with
actual anchor $v$ put $\delta=\lambda/4$ and $w_v=|(t_v+\delta
S_v)\cap\Lambda_{\pool}|$. Each of these points satisfies \eqref{eq:margin} at the
eligible anchor itself since $H_{b,i}=\varepsilon_iH_w/2$ and
$\varepsilon_i\ge10\lambda$. Thus $w_v\le c_v$ and $\sum_v w_v\le
A_{\mathrm{cov}}w$, counting even repeated anchors. By folding
(Lemma~\ref{lem:folding}), the number of sites in $7S_v$ or $4S_v$ around the
integral anchor is at most $(1+14/\delta)^r w_v$. The grouped updates, at most
$O(k_0)$ separately transferred labels at a deep group, and at most $256W+1$ heights
per old target are therefore within the claim. The scale and volume probes per thin
group use $s(D+1)^{O(D)}I^{O(1)}$ operations by Section~\ref{sec:thin-scale}. Faces
require polynomial work per source. Reading and sorting a source record are charged
when it is created. A filtered node has at most $w$ distinct sources.

At a deep anchor $KP_{\pool}\subseteq S_v$. Averaging the lattice count in
translates of $(\delta K/2)P_{\pool}$ and then subtracting one point from a
translate attaining the average gives
\[
        w_v\ge (\delta K)^r\Psi(\pool)/r! .
\]
All basis quotient orders in the canonical-core scans are at most the local
$\Psi(\pool)$. Consequently the plateau calculation uses at most
$(\kappa+1)(J+1)(J+2)\Psi(\pool)$ scans with polynomial overhead per type. The
structural input order satisfies
\[
 G_{\mathrm{in}}\le\Psi(\pool)[1000(q+1)t_0s_0]^r\le(q/\delta)^{O(q)} w_v,
\]
since $K\ge\nu$, $t_0=100q$ and $s_0/\nu=16(q+1)^3$. The construction and the two
reserve witnesses have local time \eqref{eq:reserve-time}. The implicit type
multiplicities are supplied by at most two signed parts per surviving list.
Outliers, reserve witnesses, and terminal deletions name actual labels via their
positions in those lists. The estimates \eqref{eq:window}, $k_0\le \nu Y^{O(1)}$,
the list implementation and $\sum_v w_v\le A_{\mathrm{cov}}w$ now give the
proposition. Binary capacities enter the list operations through their encoding
lengths.
\end{proof}

\subsection{Summing an entire segment of lattice restrictions}\label{sec:segments}
A coarse multiplicity bound at every proper restriction would exhaust the small
volume exponent. Instead fix one starting weight and count the distinct sublattices
that can contribute to it. The common-price argument is due to Zhou
\cite[Lemmas~4.5--4.6]{zhouknap} and its bounded-ILP form to Chen, Mao and Zhang
\cite[Lemmas~9.2--9.3]{cmzfast}. We give the summation with an arbitrary positive
exponent, since it is used at $1/k$.
\begin{lemma}[Mass of a segment of lattice restrictions]\label{lem:segment}
If a segment starts on pool $S$, then for each $z>0$,
\[
  \sum_{\pool\text{ in the segment}}w_{\pool}\Psi(\pool)^z\le C_z w_S\Psi(S)^z,
  \qquad C_z=(1-2^{-z})^{-2}.
\]
A merged node counts once at its depth. Occurrences at different depths count separately.
\end{lemma}
\begin{proof}
For each pool $\pool$ and each point $y$ in the union of its buffers over relative
depths choose $p_y\in\partial f_{\pool}(y)$ depending only on $(\pool,y)$. Follow a
route back to its segment start using the attaining predecessor at each merge.
Extending by the preferred endpoints $e_h(p_y)=[p_y a_h>c_h]$ brings the point into
the preceding buffer by Lemma~\ref{lem:deep-reduction}. The price remains supporting
because the preferred endpoint minimizes the reduced cost on each restored box
coordinate. Consequently the composite map is $U_{\pool}(y)=y+A_{S\setminus
\pool}e_{S\setminus \pool}(p_y)$ and takes values in the start buffer. For fixed
$\pool$ it is injective. Indeed, for two points $y,y'$ and $X=S\setminus \pool$,
take the scalar product
\[
  (p_y-p_{y'})(U_{\pool}(y)-U_{\pool}(y')) =
  (p_y-p_{y'})(y-y')+
  \sum_{h\in X} ((p_y-p_{y'})a_h)
      (e_h(p_y)-e_h(p_{y'})).
\] The residual term is nonnegative by subgradient monotonicity and each differing
preferred bit has strictly positive contribution by the strict tie convention. Equal
images force identical preferred bits and hence equal original residual weights.

Fix an image $u$ and one supporting price $p$ there. Every attaining decomposition
along a route to $u$ has zero total dual slack at $p$, and each part has nonnegative
slack. Thus $p$ supports every intermediate residual on the route, including when
its endpoints were extended using another supporting price. At this common price,
let $G_P(t)$ denote the canonical lattice of the cost-$t$ threshold in pool $P$. The
estimate for all supporting prices in
Lemma~\ref{lem:deep-reduction} identifies each restriction with
such a threshold lattice. Moreover $G_{P|_{G_P(a)}}(b)=G_P(\min\{a,b\})$. For $b\le
a$, nesting places the largest resilient pool at $b$ within the restriction, and
maximality gives equality. For $b\ge a$, the restricted lattice cannot exceed
$G_P(a)$ and contains its generating resilient pool. The lattices contributing to
$u$ thus form a chain among the threshold
lattices of $S$. A route of $j$ proper edges has index at least $2^j$. At this fixed
depth equal lattices are merged, distinct successive indices in chain order at least
double, and a single pool contributes at most one preimage. Ordering the
contributing pools at this depth by increasing index, the $h$th pool, starting at
$h=0$, has $\Psi(\pool)\le2^{-j-h}\Psi(S)$. The geometric sum over $j,h\ge0$ is
$C_z$ after taking power $z$. Summing over the $w_S$ starting points proves the
bound.
\end{proof}

\subsection{The root bound and the coefficient exponent}\label{sec:account}

\BoundedOptimization*

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Write $\beta=1/k$, $b=1/(4k)$ and $C_\beta=(1-2^{-\beta})^{-2}$. Choose the least
integer $\chi$ satisfying
\[
 \chi\ge 100 C_\beta(1+C_{\mathrm{thin}})(1+A_{\mathrm{cov}})(512W+2)(1+B^b).
\]
The estimate $C_\beta\le4k^2$ and \eqref{eq:window} give
$\chi\le Y^{O(1)}$. For rank $r$ and $a$ lifts so far attach the weight
\[
 V(\pool)=\chi^{r+2(T-a)}w_{\pool}\Psi(\pool)^\beta .
\]
For an equal-rank thin exit Lemma~\ref{lem:thin} bounds its contribution relative to
the parent weight by $C_{\mathrm{thin}}(c_v/w)(\Psi(\pool')/\Psi(\pool))^{\beta-b}$.
The volume loss and \eqref{eq:growth-choice} bound the sum over these exits by
$1/(100C_\beta)$. For thin exits losing $l\ge1$ dimensions the factor $(B^b/\chi)^l$
gives the same bound since $\Psi(\pool')\le\Psi(\pool)$. Face children together have
mass at most $w$ and all lose at least one rank. A lift increases both $r$ and $a$
by one, so its rank factor also falls by $1/\chi$. The total lifted mass is at most
$(256W+1)A_{\mathrm{cov}}w$ by \eqref{eq:deep-raster} and Lemma~\ref{lem:cover}.
Each of these last two families contributes at most $1/(100C_\beta)$ of the parent
potential. Thus next-segment starts from a single node have total potential at most
$V(\pool)/(4C_\beta)$.

The prefactor $\chi^{r+2(T-a)}$ is constant during a segment.
Lemma~\ref{lem:segment} therefore bounds its total potential by $C_\beta$ times its
starting potential. All next segments start with total potential at most one quarter
of that starting value. Summing geometrically, and using $V(\pool)\ge w_{\pool}$,
bounds the total mass in one decision call by $(4/3)C_\beta V(\mathrm{root})$.

At the root there is one target, the column hull is contained in
$[-\Delta,\Delta]^m$, and the generated lattice is integral in the
original coordinates. The buffer radius is at most $H_w$. By
\eqref{eq:window} and $D=(k+1)m$,
\begin{align*}
 w_0&\le (1+2H_w\Delta)^m
       \le 2^{O(km\log_2^2Y)}\Delta^{m+m/k},\\
 \Psi_0^{1/k}&=(m!)^{1/k}\Delta^{m/k},\qquad
 \chi^{m+2T}\le Y^{O(km)},\qquad
 (1+\nu)^2\le Y^{O(1)}\Delta^{2/k}.
\end{align*}
The first bound pays for the starting weights, the second for the
volume factor in the potential, and the last for the local reserve
work. Applying Proposition~\ref{prop:local}, summing the potential
and counting the polynomially many threshold calls of
Proposition~\ref{prop:correct} gives
\begin{equation}\label{eq:extratime}
  2^{O(km\log_2^2Y)}\Delta^{m+(2m+2)/k}I^{O(1)} .
\end{equation}

It remains to absorb the dependence on $\log_2\Delta$ in $Y$.
Write $y=\log_2\Delta$ and $z=y/k^2$. Then
$Y\le(D+3+k^2)(1+z)$. Since $D=(k+1)m$ and $m\ge1$,
$\log_2(D+3+k^2)=O(\log_2(2km))$. For the absolute constant $C$
in the exponent of \eqref{eq:extratime} there is an absolute $C'$
with $2C\log_2^2(1+z)\le 4z+C'$ for all $z\ge0$, by continuity
and $\log_2^2(1+z)=o(z)$. Squaring the sum of the two logarithms gives
\[
 Ckm\log_2^2Y\le O\bigl(km\log_2^2(2km)\bigr)+4my/k .
\]
Thus absorption costs $\Delta^{4m/k}$. The excess exponent from
\eqref{eq:extratime} is $(2m+2)/k\le4m/k$, including $m=1$.
Together they cost at most $\Delta^{8m/k}\le\Delta^{\eta m}$.
Finally $k\le9/\eta$ and
$\log_2(2km)\le\log_2m+O(\log_2(2/\eta))$. We obtain the deterministic bit bound
\[
 2^{O\!\left((m/\eta)\left[\log_2^2 m+\log_2^2(2/\eta)\right]\right)}
 \Delta^{(1+\eta)m}\poly(I)
\]
with absolute hidden constants and absolute polynomial degree.
For fixed $\eta$ this gives the claimed running time.
\end{proof}

\section{Extension to generalized \texorpdfstring{$n$}{n}-fold programs}\label{sec:nfold}
In this section $n$ denotes the number of blocks, called \emph{bricks}.
In brick $i$ there are $t_i$ variables, a matrix $A_i\in\mathbb Z^{r\times t_i}$ of
linking coefficients, and a matrix $B_i\in\mathbb Z^{s\times t_i}$ of local
coefficients. Both matrices may vary with $i$. The constraints are
\begin{equation}\label{eq:nf-system}
 \sum_{i=1}^n A_i x_i=b^0,\qquad
 B_i x_i=b^i\quad(1\le i\le n),\qquad
 \ell_i\le x_i\le u_i,\quad x_i\in\mathbb Z^{t_i}.
\end{equation}
Write $N=\sum_i t_i$, $d=r+s$ and let $M$ be the matrix of~\eqref{eq:nf-system}.
Then $\Delta=|M|_\infty=\max_i\{|A_i|_\infty,|B_i|_\infty\}$.
We use the input model of Theorem~\ref{th:main} and assume $\Delta\geq 1$.

\NfoldOptimization*

We adapt the construction of Jansen, Lassota and
Rohwedder~\cite[proof of Theorem~10]{jlr} within the layered augmentation
framework of Hemmecke, Onn and Romanchuk~\cite[Section~3]{nfhor}.
For a prescribed linking increment $p$, Jansen, Lassota and Rohwedder
compute the best linear gain in brick $i$ subject to $A_i y=p$,
$B_i y=0$, variable bounds and a bound on $\|y\|_1$. They use the
algorithm of Eisenbrand and Weismantel~\cite{c:ew} for these local
problems. They group bricks by colour and maintain the best gain
for each increment in each colour class using dynamic data structures.
This gives near-linear dependence on the number of variables.

We use one layer per brick and recompute the transition costs at each
augmentation step and scale. This lets us omit colour coding and the
dynamic data structures at the cost of polynomial dependence on $I$.
Coordinate bounds suffice to retain every feasible Graver direction.
We can therefore apply Theorem~\ref{th:main} directly to the $r+s$
equations in each brick, even for separable discrete convex costs.
The dynamic program tracks prefix sums of the linking increments
and requires their final sum to be zero. For a near-linear dependence
on the number of variables in sparse convex programs with a comparison
oracle, see Hunkenschr\"oder, Kouteck\'y, Levin and Vu~\cite[Theorem~2]{hk}.

\begin{proof}
The Graver basis $\mathcal G(M)$
consists of the nonzero integer kernel vectors minimal under the order $u\sqsubseteq
v$ given by $u_jv_j\ge0$ and $|u_j|\le |v_j|$ for all $j$. Two results on Graver
augmentation suffice. First set
\[
 g_s=(2s\Delta+1)^s,\qquad G=g_s(2r\Delta g_s+1)^r,\qquad R=\Delta G .
\]
Every $g\in\mathcal G(M)$ has $\|g\|_1\le G$ by Eisenbrand, Hunkenschr\"oder and
Klein \cite[Lemmas~2 and~3]{ehk}. To apply their equal-width formulation one may pad
every brick with zero columns and extend $g$ by zeros. A vector conformal to this
extension vanishes in all padded positions, so minimality is preserved.

Second, suppose $x$ is feasible and $U=\max_j(u_j-\ell_j)>0$. For each power of two
$\lambda\in[1,U]$, it suffices to find a feasible update whose cost is at most that
of $x+\lambda g$ for every feasible $g\in\mathcal G(M)$ at that scale. Include the
zero step. The best of these updates captures at least half the largest improving
Graver step at any scale, and repeated augmentation attains an optimum in
$O(N(1+\log(D_F+1)))$ iterations, where $D_F$ bounds the objective range on the box.
These are the powers-of-two and halfling convergence lemmas of Eisenbrand et al.\
\cite[Lemmas~7 and~9]{nfaugment}. Their convexity hypothesis applies by
piecewise-linear interpolation
of each univariate cost. Indeed, rounding the length of a feasible
improving Graver step down to the nearest power of two preserves
feasibility and at least half the improvement by convexity. A step
that dominates all such rounded steps therefore meets the convergence
criterion even when its own direction is outside the Graver basis. The case $N=1$
also follows directly by solving its scalar equations or minimizing one discrete
convex function by bisection. When $U=0$ the feasible point is unique. For
integer-valued costs, $\log(D_F+1)$ is polynomial in $I$ by the value-bit bound or
the binary linear-cost encoding.

\emph{One brick.} At scale $\lambda$, restrict the direction coordinate $y_{ij}$ to
the integer interval
\[
 J_{ij}=[-G,G]\cap
 \left[\left\lceil(\ell_{ij}-x_{ij})/\lambda\right\rceil,
       \left\lfloor(u_{ij}-x_{ij})/\lambda\right\rfloor\right].
\]
For $p\in[-2R,2R]^r\cap\mathbb Z^r$, compute and store the minimum $C_i(p)$ and a witness for
\[
  \min_y\ \sum_{j=1}^{t_i}\bigl(f_{ij}(x_{ij}+\lambda y_j)-f_{ij}(x_{ij})\bigr)
  \quad\text{subject to }\ B_i y=0,\quad A_i y=p,\quad y_j\in J_{ij}\cap\mathbb Z .
\]
Set $C_i(p)=+\infty$ when this system is infeasible. A forward difference of the
rescaled univariate cost sums $\lambda$ consecutive forward differences of $f_{ij}$,
hence the new cost is discrete convex. An evaluation uses two in-domain calls,
independent of $\lambda$. If both $A_i$ and $B_i$ vanish, only $p=0$ is
feasible and we minimize each cost independently. Otherwise the stacked
matrix has $d$ rows and maximum absolute entry at most $\Delta$.
Apply Theorem~\ref{th:main} with $\eta=1$, hence $k=8$. In either case
we use $2^{O(d\log_2^2 d)}\Delta^{2d}I^{O(1)}$ bit
operations per entry. Indeed $\log(G+1)$ and the bit lengths of the
increment, intervals and rescaled costs are polynomial in $I$.

\emph{Combining bricks.} Put $S=[-R,R]^r\cap\mathbb Z^r$, initialize $D_0(0)=0$ and
$D_0(z)=+\infty$ elsewhere, and compute
\[
 D_i(z)=\min_{z'\in S}\bigl(D_{i-1}(z')+C_i(z-z')\bigr),\qquad z\in S .
\]
A finite path to $D_n(0)$ concatenates the stored brick witnesses into a feasible
step, since all local constraints and bounds were imposed in $C_i$ and the linking
increments sum to zero. Every feasible $x+\lambda g$, $g\in\mathcal G(M)$, has its
brick coordinates in their direction intervals and every prefix satisfies
\[
  \left\|\sum_{i=1}^j A_i g_i\right\|_\infty\le\Delta\sum_{i=1}^j\|g_i\|_1\le R.
\]
Consequently its sequence of states occurs in the dynamic program, where its brick
costs can only decrease. Traceback from zero therefore provides the required update.
The zero move is feasible, and termination when the best update has zero improvement
follows from the augmentation lemmas.

\emph{Finding a starting point.} Empty boxes are rejected immediately. Check the
right-hand sides of bricks with no variables before deleting them, and decide a
system with no variables by substitution. Then take $x^0=\ell$. Add a pair of
nonnegative artificial variables with coefficients $+1,-1$ for each local row in its
brick, and such a pair in the first brick for each linking row. Each artificial
column is zero outside its row. Bound each new variable by the largest absolute
residual of $x^0$. Assign the positive and negative parts of the residual in each
row to its pair. These choices give a known feasible point. Minimize the sum of the
artificial variables by the preceding augmentation algorithm. A zero optimum yields
an original feasible witness and a positive optimum certifies infeasibility. Since
$\Delta\ge1$, the added unit columns preserve $r,s,\Delta$ and have
polynomial encoding size. This is the
usual artificial-variable first phase for $n$-fold augmentation
\cite[Lemma~3.8]{nfhor}.

\emph{Running time.} The number of scales, iterations and bricks, including in the
artificial-variable phase, is polynomial in $I$. Per brick and scale there are at
most $(4R+1)^r$ local calls and $(2R+1)^{2r}$ pairs of prefix states. Thus the
parameter factor is at most a constant times
\[
 (4R+1)^{2r}+(4R+1)^r\,2^{O(d\log_2^2 d)}\Delta^{2d} .
\]
Let $h=r(r+1)(s+1)$ and $K=(2s+1)^{s(r+1)}(2r+1)^r$.
Since $R\le K\Delta^{(r+1)(s+1)}$, the two
coefficient exponents are $2h$ and $h+2d$. The identity $h-2d=(r-1)((r+2)s+r)\ge0$
bounds both by $2h$. Finally $2r\log(5K)=O(r^2s\log(rs+2))$, which proves the
theorem.
\end{proof}
With $r=0$ the bricks are independent few-row problems. With $s=0$ all variables
form one linking system.
Apply Theorem~\ref{th:main} to each nonzero system. For zero matrices, check feasibility directly and minimize each objective component independently.

\section{Conditional lower bounds for binary integer programs}\label{sec:bounds}

We give two reductions to systems with binary matrices and binary
variables. The first encodes the edges of a graph in a linear objective
and then converts the objective into feasibility constraints. The second
encodes adjacency directly in the constraints and keeps the input length
polynomial in the number of rows. Both reductions use the following
encoding of disjoint equations.

\subsection{Encoding many equations with small coefficients}

We call a row \emph{ternary} if all its coefficients belong to
$\{-1,0,1\}$. In the first reduction we use ternary rows to represent
the digits of a vertex name. In the second they enforce consistency
between vertex choices.

\begin{lemma}[Encoding disjoint equations]\label{lem:ternary-encoding}
Let $d$ be a sufficiently large multiple of eight, $N=2^d$ and
$r=2^{d/8}$. There is an integer $M$ with $3N/4\le M\le N$ for
which the following holds. Consider $q\le M$ equations
\[
      \sum_{j\in J_i}\alpha_{ij}X_j=0
           \qquad (1\le i\le q)
\]
with disjoint supports $J_i$, integer coefficients
$|\alpha_{ij}|\le r-1$ and integer variables $|X_j|\le U_j$.
They are equivalent, after projection, to $N$ ternary equations
with at most $N$ additional integer variables of absolute value
at most $N\sum_j U_j$. The construction takes time polynomial in
$N$ and the input length.
\end{lemma}
\begin{proof}
Put $a=\lfloor d/2-\sqrt d\rfloor$ and $b=\lceil d/2+\sqrt d\rceil$.
List as $S_1,\ldots,S_M$ all subsets of $[d]$ of cardinality between
$a$ and $b$. The size of a uniform random subset has mean $d/2$ and
variance $d/4$, so Chebyshev's inequality gives $M\ge3N/4$.

Choose $u_1,\ldots,u_d\in\mathbb F_2^{d/4}$ so that no nonempty sum
of at most $b-a$ distinct vectors vanishes. At each step avoid the
sums of at most $b-a-1$ earlier vectors, including the empty sum.
There are at most $d^{O(\sqrt d)}<2^{d/4}$ forbidden choices for
large $d$. For each $i$ define
\[
 G_i=\{(u_j^{\mathsf T}t)_{j\in S_i}:t\in\mathbb F_2^{d/4}\}
       \subseteq\mathbb F_2^{S_i}.
\]
This subspace has at least $2^{a-d/4}\ge r$ cosets. Fix an ordering
of those cosets. For $x\in\{0,1\}^d$, write
$\chi_T(x)=(-1)^{\sum_{j\in T}x_j}$ and $x^T=\prod_{j\in T}x_j$.
For $0\le v<r$ define a column indexed by the $N$ possible $x$ by
\[
 D_{iv}(x)=\chi_{S_i}(x)\,
 \mathbf 1\{x|_{S_i}\text{ lies in one of the first }v
                       \text{ cosets of }G_i\}.
\]
For every $T\subseteq[d]$ with $|T|\ge a$, its Walsh coefficient is
\begin{equation}\label{eq:digit-projection}
 \frac1N\sum_x D_{iv}(x)\chi_T(x)=
 \begin{cases}
     v|G_i|/2^{|S_i|},& T=S_i,\\
     0,& T\ne S_i.
 \end{cases}
\end{equation}
Indeed, for $T=S_i$ the product is the indicator of the chosen
cosets. A coordinate in $T\setminus S_i$ gives cancellation. If
$T\subsetneq S_i$, then $1\le |S_i\setminus T|\le b-a$ and
$\sum_{j\in S_i\setminus T}u_j\ne0$. Thus the character
$\chi_{S_i\setminus T}$ has mean zero on each coset of $G_i$.

Introduce one integer $h_T$ for each $|T|<a$ and impose one row
for each $x\in\{0,1\}^d$,
\[
 \sum_{i=1}^{q}\sum_{j\in J_i}
  \operatorname{sgn}(\alpha_{ij})D_{i,|\alpha_{ij}|}(x)X_j
       +\sum_{|T|<a} h_T x^T=0 .
\]
Disjointness makes every row ternary. Each monomial of degree below
$a$ is orthogonal to $\chi_{S_i}$, so projection onto $\chi_{S_i}$
recovers the $i$th equation by \eqref{eq:digit-projection}.

Conversely, if the original equations hold, every Walsh coefficient
of the double sum of degree at least $a$ vanishes. As
$\chi_T(x)=\prod_{j\in T}(1-2x_j)$, the sum is a multilinear
polynomial of degree below $a$. Its values on the Boolean cube are
integers of magnitude at most $\sum_j U_j$. By inclusion--exclusion
each monomial coefficient is a signed sum of at most $N$ such values.
The integers $h_T$ can therefore cancel the polynomial within the
stated bounds. The greedy search enumerates $d^{O(\sqrt d)}$ sums
per step. The subspaces, their cosets and the columns can all be
listed in polynomial time in $N$ by enumerating the relevant binary
words.
\end{proof}

\subsection{Explicit linear objectives and parameterized Clique}
\label{sec:clique-linear}

We use the running-time transfer from parameterized Clique of Molter
\cite[Section~1.2 and Lemma~1]{molter}. Write
$h(m)=o_{\mathrm{eff}}(m\log(m+2))$ if there is a computable cutoff
$T$ such that, for every positive integer $j$,
\[
              h(m)\le \frac{m\log_2(m+2)}{j}
                    \qquad\text{for all }m\ge T(j).
\]
Clique asks whether a simple graph on $n$ vertices contains $k$
pairwise adjacent vertices. It is $\mathrm{W[1]}$-complete with
parameter $k$, so an algorithm taking $f(k)n^{O(1)}$ time with
computable $f$ would imply $\mathrm{FPT}=\mathrm{W[1]}$.

\begin{samepage}
\BinaryLowerBounds*
\end{samepage}
\begin{proof}
Let $G$ be the input graph. Assume $2\le k\le n$ and number the
vertices from $0$ to $n-1$. Take the parameters of
Lemma~\ref{lem:ternary-encoding}, choosing the least sufficiently
large multiple $d$ of eight such that
\[
             r^q\ge n,\qquad q=\lfloor M/3\rfloor .
\]
Here the lower threshold on $d$ in the lemma is an absolute constant.
Since $M=\Theta(2^d)$ and $\log_2 r=d/8$, the inequality at $d$ and
minimality at $d-8$ give $Md=\Theta(\log(n+2))$. Consequently
\[
       N=O\left(\frac{\log(n+2)}{\log\log(n+4)}\right),
       \qquad N^{M+2}=n^{O(1)} .
\]

\paragraph{Vertex names with unique pair sums.}
For vertex $v$, concatenate its $q$ base-$r$ digits and the $2q$
base-$r$ digits of $v^2$, including leading zeros in each field.
Append zeros to length $M$ and read the resulting string in base $N$
as $s(v)$. Both fields fit because $v<n\le r^q$.

The sum $s(u)+s(v)$ determines the unordered pair $\{u,v\}$ with
multiplicity. Indeed $2(r-1)<N$, so no carry occurs in base $N$.
Evaluating the two fields of digit sums with place values in base $r$
gives $u+v$ and $u^2+v^2$. These determine $uv$, hence the two roots
of the quadratic with sum $u+v$ and product $uv$. Define
\[
 \begin{aligned}
 P(t)&=\mathbf 1\{t\notin\{s(v):v\in V(G)\}\},\\
 B(t)&=\mathbf 1\{t\notin\{s(u)+s(v):\{u,v\}\in E(G)\}\}.
 \end{aligned}
\]
The ranges below have polynomial size in $n$, so both functions
can be tabulated in polynomial time.

\paragraph{Encoding one vertex choice.}
We construct a system whose final coordinate $y_M$ can represent any
vertex name. To impose the penalties $P$ and $B$ using convex costs,
we also need a separable convex expression equal to $-y_M^2$ on the
feasible set. For $1\le i\le M$ use an integer $0\le z_i<r$ and binary selectors
$p_{iv}$, $0\le v<r$. Impose
\[
      \sum_{v=0}^{r-1}p_{iv}=1,\qquad
      z_i-\sum_{v=0}^{r-1}v p_{iv}=0 .
\]
Keep the first $M$ equations and encode the second family in $N$
ternary rows by Lemma~\ref{lem:ternary-encoding}. Every string of
$M$ digits in $\{0,\ldots,r-1\}$ is attainable.

To read these digits in base $N$, fix $y_0=0$ by its bounds and impose
\begin{equation}\label{eq:digit-recursion}
 y_i=N y_{i-1}+z_i,\qquad w_i=N y_{i-1}-z_i
       \qquad(1\le i\le M).
\end{equation}
To implement these multiplications, use the $N\times N$ Walsh
matrix $H=(\chi_T(x))_{x,T}$. Orthogonality gives
$H^{\mathsf T}H=N\,\mathrm{Id}_N$. Pad $(y_0,\ldots,y_{M-1})$
with zeros to a vector $Y$ of length $N$. With auxiliary integer
vectors $A',B'$, impose $A'=HY$ and $B'=H^{\mathsf T}A'$.
Use $B'_i$ in place of $N y_{i-1}$ in \eqref{eq:digit-recursion}.
These $2N+2M$ rows are ternary. Bounds of $N^{M+2}$ in absolute
value suffice for all new variables, since $y_i<N^i$ for $i\ge1$
and each matrix multiplication increases the maximum absolute
entry by at most a factor of $N$. Take $0\le y_M<N^M$. The system
uses $3N+3M$ ternary rows and polynomially many variables in $N$.

Set $c_i=(2N^2)^{M-i}$. Multiply
$y_i^2+w_i^2=2N^2y_{i-1}^2+2z_i^2$ by $c_i$ and sum over $i$.
As $c_{i-1}=2N^2c_i$, the intermediate squares cancel.
Substituting $z_i^2=\sum_v v^2p_{iv}$ gives
\begin{equation}\label{eq:digit-square}
 y_M^2+\sum_{i=1}^M c_iw_i^2
      -2\sum_{i=1}^M\sum_{v=0}^{r-1}c_i v^2p_{iv}=0
\end{equation}
at every feasible point. The last two terms form a separable discrete
convex expression equal to $-y_M^2$.

\paragraph{Penalties for vertices and pairs.}
Make one independent copy of this system for each of the $k$ positions.
In copy $i$, denote the final coordinate by $t_i$ and the last two
terms of \eqref{eq:digit-square} by $R_i$. Thus $R_i=-t_i^2$.
For each $i<j$ add two equations
\[
                a_{ij}=t_i+t_j,\qquad b_{ij}=t_i-t_j ,
\]
using bounds $\pm 2N^M$ for the two new integer variables. Minimize
\[
 \sum_{i=1}^k\big(t_i^2+P(t_i)+(2k-1)R_i\big)
       +\sum_{i<j}\big(a_{ij}^2+B(a_{ij})+b_{ij}^2\big).
\]
Adding a zero-one function to the square leaves second differences
nonnegative. Thus the objective is separable discrete convex. The
identity $a_{ij}^2+b_{ij}^2=2t_i^2+2t_j^2$ reduces the objective at
every feasible point to
\[
              \sum_i P(t_i)+\sum_{i<j}B(t_i+t_j).
\]
Every vertex name is attainable. The minimum is zero exactly when
$G$ has a $k$-clique, since the sum of two equal names cannot be
the sum of the endpoints of an edge in a simple graph. The row
count so far is
\begin{equation}\label{eq:clique-rows}
       k(3N+3M)+2\binom{k}{2}
       =O\left(k^2+\frac{k\log(n+2)}{\log\log(n+4)}\right).
\end{equation}

\paragraph{Binary variables and explicit costs.}
All variable ranges and cost magnitudes are polynomial in $n$ with
an absolute degree. In particular $(2N^2)^M=n^{O(1)}$. Replace
each integer variable on $[\ell,u]$ by $\ell$ plus the sum of
$u-\ell$ binary variables with the same column. Assign the bits the
successive marginal costs and record the cost at $\ell$ as a constant.
For each count the cheapest bits form a prefix, so this preserves the
minimum without adding rows.

Complement every bit of negative cost, updating the right-hand sides
and the constant. Write $K_*$ for the negative of the resulting
constant. The linear costs are now nonnegative integers. Every
feasible vector has linear cost at least $K_*$ and equality is
attainable precisely for a yes-instance of Clique.

Convert a ternary row $(a^+-a^-)x=b'$ to binary rows by introducing
$J=\|a^-\|_1$ fresh zero-cost bits with sum $z$, where $a^+,a^-$
are the positive and negative parts of the row. Impose
\[
                a^+x+z=b'+J,\qquad a^-x+z=J .
\]
For every $x$ the second equation permits exactly the required slack
$z=J-a^-x$. A negative right-hand side certifies infeasibility
immediately. The resulting optimization instance has at most twice
the row count in \eqref{eq:clique-rows} and length $n^{O(1)}$.

\paragraph{A single cost equation for feasibility.}
For part~\textup{(ii)} impose $\sum_j c_jx_j=K_*$ on the nonnegative
linear costs. Reject any target outside $[0,\sum_jc_j]$. Write
the coefficients and target with $b_*=O(\log(n+2))$ binary digits,
enough to represent the total $\sum_jc_j$. For $0\le h<b_*$ impose
\[
     \sum_j c_{jh}x_j+u_h=K_{*h}+2u_{h+1},
           \qquad u_0=u_{b_*}=0 ,
\]
where $c_{jh}$ and $K_{*h}$ denote the respective digits.
Ordinary addition supplies nonnegative integer carries bounded by
the number of bits $x_j$. Conversely, weighting the rows by $2^h$
and summing cancels all carries. Use a second copy of each internal
carry with an equality row to replace its doubled occurrence by a
sum. Expand both copies in unit bits and convert the ternary rows
as above. This adds only $O(\log(n+2))$ rows with an absolute
constant, and the length remains polynomial in $n$.

\paragraph{Running-time implications.}
For part~\textup{(i)}, \eqref{eq:clique-rows} gives
$m\log_2(m+2)\le g(k)\log_2(n+2)$ for a computable integer function
$g$. For instance, one may take
$g(k)=C(k+1)^2\lceil\log_2(k+2)\rceil$ for a sufficiently large
absolute integer $C$. If $m\ge T(g(k))$, the exponential factor
is at most $n+2$. For smaller $m$, the cutoff $T(1)$ and a constant
bounding the finitely many exponents below $T(1)$ give a computable
bound on that factor in terms of $k$ alone.

For part~\textup{(ii)}, if $\log_2\log_2(n+4)\ge k$, the row count
including the cost equation is $O(k^2+\log(n+2))$ with an absolute
constant. Otherwise $n$ itself is bounded by a computable function
of $k$ and we may use exhaustive search. Both algorithms therefore
put Clique in $\mathrm{FPT}$.
\end{proof}

\subsection{A polynomial-size reduction for feasibility}\label{sec:grid-clique}

The $k\times k$ Clique Hypothesis of Szeider \cite{szeider} states
that no deterministic $2^{o(k\log k)}$ algorithm decides whether a
graph with $k$ rows of $k$ vertices has a clique containing one vertex
from each row. Here the clique size grows with the input, so an $n^{ck}$ bound for fixed
$c>0$ still has exponent $\Theta(k\log k)$ when $n=k^2$.

\GridCliqueLowerBound*
\begin{proof}
We first extend Lemma~\ref{lem:ternary-encoding} to a family of
$k$ homogeneous equations on disjoint sets of variables, with
coefficients of magnitude $k^{O(1)}$. Suppose the number of variables
and the magnitudes of their bounds are polynomial in $k$. Choose
the least admissible $d$ with $M\ge k$. Then $N=\Theta(k)$ and
$r=N^{1/8}$. Put $B=r-1$ and split each coefficient into a constant
number of base-$B$ digits, giving every digit the sign of that
coefficient.

For one equation let $S_h$ denote the linear form given by its
digits at position $h$, so the equation is
$\sum_{h=0}^{t-1}B^h S_h=0$. Introduce signed integer carries and
impose
\[
       S_h+u_h-Bu_{h+1}=0\quad(0\le h<t),\qquad u_0=u_t=0 .
\]
Summing with place values recovers the original equation. Conversely,
if it holds, the lower-digit subtotal $\sum_{j<h}B^jS_j$ is
divisible by $B^h$ and the quotient supplies $u_h$. These carries
are polynomially bounded. At a fixed position, the $k$ equations
still have disjoint supports, and every coefficient has magnitude
at most $r-1$. Lemma~\ref{lem:ternary-encoding} with fresh
auxiliaries for each position now gives $O(k)$ ternary rows and
polynomial size.

\paragraph{Consistency by two moments.}
Make a left and a right copy of each of the $k$ rows of the graph.
Between copies of the same row allow only equal labels. Between
different rows allow precisely the pairs of adjacent vertices.
Introduce a binary variable $x_e$ for every allowed left-right
pair $e$. At each of the $2k$ row copies $i$, choose a label with
binary selectors $z_{iv}$, $v\in[k]$. Write $a_i(e)$ for the label
of the endpoint of $e$ in copy $i$. Impose
\[
 \sum_v z_{iv}=1,\qquad \sum_{e\ni i}x_e=k,\qquad
 \sum_{e\ni i}a_i(e)^j x_e-k\sum_v v^jz_{iv}=0
                       \quad(j=1,2).
\]
Keep the first two equations directly. Apply the encoding above
separately for each side and each moment. Within each of these
four families every edge has just one endpoint, so the supports
are disjoint.

If $v_i$ is the chosen label, the degree and moment equations give
\[
              \sum_{e\ni i}(a_i(e)-v_i)^2x_e=0 .
\]
Thus every selected pair uses the chosen labels at both ends.
There is at most one selected pair between any two opposite row
copies because the variables are binary. Degree $k$ therefore
forces a pair between every left and every right copy. The diagonal
pairs identify the two choices for each row, and all other pairs
certify a clique. Conversely, a clique gives a feasible assignment
by selecting exactly those $k^2$ pairs.

Expand the bounded integer auxiliaries into unit bits and convert
the signed rows to binary rows as in Theorem~\ref{th:clique-linear}.
All moment equations are homogeneous, and every auxiliary interval
contains zero. Thus after translation the right-hand side of each
signed row is at least the negative of the number of negative
entries, so the binary rows have nonnegative right-hand sides.
The direct equations retain nonnegative right-hand sides as well.
There are $m=\Theta(k)$ rows and both the construction time and
encoding length are polynomial in $k$. The proposed feasibility
algorithm would decide the original instance in $2^{o(k\log k)}$
time.
\end{proof}

\section{Open questions}\label{sec:open}

For constant coefficients, Theorem~\ref{th:main} gives a running time
of $2^{O(m\log^2 m)}\poly(I)$. Under the $k\times k$ Clique Hypothesis,
Theorem~\ref{th:grid-clique} rules out $2^{o(m\log m)}\poly(I)$ time
even for binary feasibility. Can we close this logarithmic gap in the
row exponent and obtain
\[
  2^{O_\eta(m\log m)}\,\Delta^{(1+\eta)m}\poly(I)
\]
for unrestricted matrices? In the present analysis, the number of
scales in the thin transfer and the logarithm of the ratio between
successive scales both grow logarithmically in $m$ at fixed $\Delta$.
Their product enters the logarithm of the initial window radius.

A second question concerns the coefficient exponent. Can one achieve
$2^{O(m\log^2 m)}\Delta^m\poly(I)$ with an absolute polynomial degree?
Letting $\eta$ tend to zero in the current estimate does not give
this bound. The cost of the reserve grows with $1/\eta$, and the
summation over sublattices in Lemma~\ref{lem:segment} needs a positive
power of the normalized volume.

\section*{AI Disclosure}
The authors used ChatGPT Astra to obtain the results and to draft the paper.

\clearpage
\begingroup
\small
\raggedright
\interlinepenalty=10000
\bibliographystyle{plainurl}
\bibliography{Bounded_ILP_Uniform_and_Nfold_v3}
\endgroup

\end{document}